\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,top=1in,bottom=1.05in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{color}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Breaking the Cubic Barrier in Two-Player Entangled and Commuting-Operator Parallel Repetition},
  pdfauthor={Peiwei Wu, Qian Peng},
  pdfsubject={Parallel repetition for finite two-player nonlocal games}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\model}{\mathsf M}
\newcommand{\cq}{C_q}
\newcommand{\cqc}{C_{qc}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}

\title{Breaking the Cubic Barrier in Two-Player Entangled and Commuting-Operator Parallel Repetition}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{January 1, 2027}

\begin{document}
\color{black}
\maketitle
\vspace{-1.1em}
\begin{abstract}
Let $G$ be a finite two-player game with answer alphabets $A,B$
and arbitrary joint question law. Put $q=\min\{|A|,|B|\}$. For
finite-dimensional entangled strategies and for commuting-operator
strategies, let $\varepsilon$ be the single-game gap in the respective
model. In $n$ independent repetitions the probability of losing at
most $\varepsilon n/12288$ rounds is bounded by
$\exp(-2^{-48}\varepsilon^{5/2}n/(1+\ln q))$, even when each
player measures jointly across all repetitions.
To our knowledge this is the first uniform gap power $5/2$ for
general games in both models. The alphabet dependence matches that
of Sandhu's cubic bound.

A degree-$d$ Chebyshev polynomial suppresses amplitudes at loss
fraction $\alpha$ or higher by a factor at most $2e^{-2d\sqrt\alpha}$.
Factoring the signed matrix of amplitudes costs $O(d(1+\ln q))$ in
relative entropy. We transfer the argument to arbitrary commuting
strategies, including type~III algebras, by approximating finite
correlation tables. We recover quadratic decay for disjoint blocks.
When non-block predicates have probability $O(\varepsilon)$, we
retain the quadratic power with only logarithmic dependence on $q$.
A uniform quadratic bound for general games remains open.
\end{abstract}

\section*{The repetition bound}
\addcontentsline{toc}{section}{The repetition bound}
A finite game $G=(X,Y,A,B,\mu,V)$ has nonempty question and answer
alphabets, a distribution $\mu$ on $X\times Y$, and a Boolean predicate
$V(x,y,a,b)$. The referee sends $x$ to Alice and $y$ to Bob, who
answer without communicating. In $G^{\otimes n}$ the referee draws
$n$ independent question pairs and accepts if all $n$ answer pairs pass.
Each player may make a joint measurement depending on the entire
local question string.

In $\cq$ the players use finite-dimensional tensor-product strategies
with no dimension bound. In $\cqc$ their positive operator-valued
measures (POVMs) act on one Hilbert space and commute across players.
Write $\omega^{\model}$ for the supremal winning probability.
All logarithms are natural unless the base is indicated.

\begin{theorem}[Uniform parallel repetition]\label{thm:main}
Let $\varepsilon=1-\omega^{\model}(G)$ for $\model\in\{\cq,\cqc\}$.
For $n\ge1$,
\begin{equation}\label{eq:main}
 \omega^{\model}(G^{\otimes n})\le
 \exp\!\left(-\frac{2^{-48}\varepsilon^{5/2}n}{1+\ln\min\{|A|,|B|\}}\right).
\end{equation}
The same bound holds for the probability of at most
$\varepsilon n/12288$ losses in model $\model$.
\end{theorem}

The threshold allows $\lfloor\varepsilon n/12288\rfloor$ losses.
The question law may have arbitrarily small atoms and need satisfy
no anchoring or spectral assumption. The commuting model includes
type~III von Neumann algebras. We write $\omega^*=\omega^{\cq}$ and
$\omega^{\mathrm{qc}}=\omega^{\cqc}$, always taking the gap in the
same model as the repeated strategy.

\subsection*{The cubic rate and the smaller alphabet}
\addcontentsline{toc}{subsection}{The cubic rate and the smaller alphabet}
Write $q=\min\{|A|,|B|\}$ and $L=1+\ln q$. Sandhu
\cite[eqs.~(6.4)--(6.5)]{sandhu} proved an all-win bound in both
models with rate per coordinate
$2^{-75}\varepsilon^3/(\varepsilon+\kappa)$. The parameter $\kappa$
depends on how one partitions the accepting answer pairs into
rectangles. Choosing between row and column partitions gives
$\kappa\le\tfrac12\ln q$. Disjoint blocks, including projection games,
admit $\kappa=0$ and hence a quadratic rate
\cite[Theorem~A]{sandhu}.

For the threshold comparison, let $\delta$ denote the excess of the
required win fraction over $1-\varepsilon$, where $0<\delta\le\varepsilon$.
For identical games the weighted loss in Sandhu's commuting bound
\cite[eq.~(6.7)]{sandhu} is $\varepsilon$ times the loss count.
Setting $C_0=\kappa/\varepsilon$ and $r=\delta/\varepsilon$ gives,
at the excess $\delta=(1-1/12288)\varepsilon$ of \thmref{thm:main},
\[
 2^{-85}\frac{\delta^5}{\varepsilon^2(\varepsilon+\kappa)}
 =2^{-85}(1-1/12288)^5\frac{\varepsilon^3}{\varepsilon+\kappa}.
\]
Our threshold result treats this particular excess. At fixed $q\ge2$
the gain over the worst-case cubic rate is of order
$\varepsilon^{-1/2}$ as $\varepsilon\downarrow0$. A small $\kappa$
can already give a stronger estimate. For instance, $q=1$ forces
$\kappa=0$ in the star partition. We return to this distinction in
\secref{sec:sparse}.

\paragraph{Earlier repetition theorems.}
Holenstein \cite[Theorems~2.5 and~9.3]{holenstein} gave a cubic rate
for classical games and a quadratic rate for the nonsignaling value.
For entangled players, Kempe and Vidick \cite{kv} obtained soundness
amplification with modified tests. Dinur, Steurer and Vidick
\cite[Theorem~1 and Section~5]{dsv} proved exponential decay for
projection games and developed quantum correlated sampling.
For free games, the quantum search argument of Chung, Wu and Yuen
\cite[Theorem~1.1]{cwy} gives power $3/2$ in its stated range of
lengths. Bavarian, Vidick and Yuen established repetition results for
anchored games \cite{bvy} and via fortification \cite{fortification}.

For arbitrary question laws and predicates, Yuen \cite[Theorem~1]{yuen}
proved polynomial decay in the number of repetitions. OpenAI
\cite[Chapter~6, Theorem~1.1]{tenadvances} proved exponential all-win
decay in finite dimension with gap power $13$. An August note
\cite[pp.~2--3]{cover} proposed, conditional on the lemmas of that
chapter, replacing $|A||B|$ in the logarithm by the maximum nonnegative
rank of the supported acceptance matrices, at most $q$.
Song \cite{song} reduced the gap power to three.
Jain \cite[Theorem~1.1]{jain} recovered the
cubic rate using conditional relative entropy.

For thresholds, OpenAI's later paper \#277
\cite[Theorem~1.1 and Corollary~5.2]{openai} gives finite-dimensional
rates of order $\delta^5$ uniformly in the question law and $\delta^3$
for a fixed law, up to the answer-length factor. Jain
\cite[Corollary~5.2]{jain} obtained a uniform rate proportional to
$\delta^5/(\varepsilon^2(1+\ln(|A||B|)))$. Goel
\cite[Theorem~1.1]{goel} proved a cubic threshold bound for commuting
strategies with a constant depending on the maximal correlations
within the support components.

\paragraph{Complementary results.}
Our multiplayer work \cite{pengwu} studies commuting-operator games
with locally identifiable components for three or more players.
Our fixed-gap lower bound \cite{wupeng} gives, for every integer
$r\ge2$, games of value $3/4$ in both quantum models whose asymptotic
base-two repetition rate is at most $1/r$. Thus even at gap $1/4$
the exponential rate can be arbitrarily small as the alphabets grow.
The optimal dependence on $q$ remains open.

\subsection*{How the exponent arises}
\addcontentsline{toc}{subsection}{How the exponent arises}
Suppose the probability of winning nearly all coordinates exceeds
the bound in \eqref{eq:main}.
We test a random half of the coordinates and use the others to build
a strategy for one fresh question pair. The test has two competing
requirements. It must suppress transcripts with many losses even
after normalization, and it must leave enough information hidden that
the players can reproduce the state on an untested coordinate locally.

The cost of reconciling these requirements determines the power of
$\varepsilon$. Local preparation incurs an infidelity of order
$\sqrt{s}$ when the mean conditional relative-entropy difference per
untested coordinate is $s$. To keep this error below a small fraction
of the gap, the total relative entropy must stay within a budget
of order $\varepsilon^2 n$ in this argument.
A degree-$d$ polynomial in the test loss fraction costs $O(dL)$,
apart from normalization, so we can take $d$ of order
$\varepsilon^2 n/L$. At a cutoff $\alpha$ proportional to $\varepsilon$,
a suppression exponent $d\alpha$ would give a cubic rate.
The Chebyshev polynomial gives $d\sqrt\alpha$ at the same cost,
yielding $\varepsilon^{5/2}n/L$.

The key is to factor the matrix of signed amplitudes for fixed test
questions. This use of the square-root gain from search \cite{cwy}
works even when the two questions are correlated. The factors give a
separate comparison state for each player, as in Sandhu's construction
\cite{sandhu}. We order the question references in opposite directions
so that the relative-entropy differences telescope \cite{jain}.
Smooth correlated sampling \cite{song,jain} then turns the two local
descriptions into a state on which the players can measure their answers.

Sections~\ref{sec:test}--\ref{sec:parameters} prove the finite-dimensional
bound. The proof continues in \secref{sec:commuting} with the transfer
to the commuting model. Sections~\ref{sec:structural} and~\ref{sec:benchmarks}
give refinements and examples. \secref{sec:limits} examines the costs
of preparation and filtering separately.

\begin{center}
\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{0.91\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Hypothesis & Event & Rate per coordinate \\
\midrule
Arbitrary game & Few losses & $2^{-48}\varepsilon^{5/2}/L$ \\
Disjoint blocks & All wins & $2^{-40}\varepsilon^2$ \\
Component gap $\lambda$ & Few losses & $2^{-26}\lambda\varepsilon^{3/2}/L$ \\
Non-block mass $\beta$ & All wins &
$2^{-49}\varepsilon^2\sqrt{\varepsilon/\max\{\beta,\varepsilon\}}/L$ \\
\bottomrule
\end{tabular*}
\end{center}
Here a rate $r$ means an upper bound $e^{-rn}$, and few losses means at
most $\varepsilon n/12288$. The last row assumes $\varepsilon>0$.

\section{A polynomial test and two one-sided comparisons}\label{sec:test}
For Sections~\ref{sec:test}--\ref{sec:parameters}, fix the finite-dimensional
model and use $\varepsilon=1-\omega^*(G)$. Write $q=\min\{|A|,|B|\}$
and $L=1+\ln q$. We may remove questions of zero marginal probability.
Inner products are linear in the second argument. A POVM is a family
of positive operators summing to the identity.
With shared unit vector $\eta$ and local POVMs $(M^x_a)_a,(N^y_b)_b$,
the probability of $(a,b)$ given $(x,y)$ is
$\langle\eta,(M^x_a\otimes N^y_b)\eta\rangle$.
In the commuting model the product $M^x_a N^y_b$ replaces the tensor
product. The same descriptions apply to strings in a repeated game.

\subsection{Factoring the test matrix}

We say that a real matrix $F=(F_{ab})$ has \emph{factorization bound} $K$ if
\[
 F_{ab}=K\langle u_a,v_b\rangle,\qquad
 \|u_a\|,\|v_b\|\le1 .
\]
The least such $K\ge0$ over real Euclidean vectors is the $\gamma_2$
norm of $F$. We need only
upper bounds. Appending mutually orthogonal private coordinates makes
all the vectors unit vectors. Weighted orthogonal sums add the bounds
when matrices are added, and tensor products multiply the bounds for
entrywise products. Either side can carry a sign. The all-ones
matrix has bound one. A Boolean matrix with smaller side of size $q$ has
bound $\sqrt q$. For instance, if there are $q$ rows, pair the standard
basis vectors with the columns divided by $\sqrt q$. Repeating rows
or columns preserves a factorization bound.

Fix a test set $C$ of size $0<k<n$ and both its question strings $h$.
Write $a,b$ for the respective \emph{test answer strings} and $t_h(a,b)$
for the fraction of test coordinates lost. This matrix has bound
$\sqrt q$, since it is an average of coordinate loss matrices lifted
to strings. For $0<\alpha\le1/256$ and integer $d\ge1$, put
\begin{equation}\label{eq:polynomial}
 z(t)=\frac{1+\alpha-2t}{1-\alpha},\qquad
 f(t)=\frac{T_d(z(t))}{T_d(z(0))},\qquad F_h(a,b)=f(t_h(a,b)).
\end{equation}
Here $T_0=1$, $T_1=z$ and $T_{j+1}=2zT_j-T_{j-1}$ define the
Chebyshev polynomials of the first kind.

\begin{lemma}[Filter estimates]\label{lem:filter}
The polynomial in \eqref{eq:polynomial} satisfies
\begin{equation}\label{eq:decay}
 f(0)=1,\quad |f|\le1\text{ on }[0,1],\quad
 |f(t)|\le 2e^{-2d\sqrt\alpha}\quad(\alpha\le t\le1).
\end{equation}
Every matrix $F_h$ admits the uniform bound
\begin{equation}\label{eq:factor}
 K=(9\sqrt q)^d,\qquad \ln K\le 3dL .
\end{equation}
\end{lemma}
\begin{proof}
The addition rules give $T_j(\cos u)=\cos(ju)$ and
$T_j(\cosh u)=\cosh(ju)$. The map $z$ takes $[\alpha,1]$ onto
$[-1,1]$ and decreases from $z(0)$ to $1$ on $[0,\alpha]$.
Since $\operatorname{arcosh} z(0)=2\operatorname{artanh}\sqrt\alpha
\ge2\sqrt\alpha$, the denominator in \eqref{eq:polynomial} is at least
$\tfrac12 e^{2d\sqrt\alpha}$ and at least one. This proves \eqref{eq:decay}.
The matrix $z(t_h)$ has bound at most
$(1+\alpha+2\sqrt q)/(1-\alpha)\le4\sqrt q$.
The recurrence gives bounds $(9\sqrt q)^j$ by induction, since
$8/9+1/(81q)<1$. Dividing by $T_d(z(0))$ and taking logarithms gives \eqref{eq:factor}.
\end{proof}

\subsection{Separate comparisons for the two players}\label{sec:comparisons}

The sign in \eqref{eq:polynomial} matters. For two tests with $d=2$
and $\alpha=1/256$, the amplitudes for zero, one and two losses are
$1,-65023/67073,65025/67073$, respectively. We factor these amplitudes
before squaring them to obtain the probabilities. This lets us use
one factor for each of two partial traces.

Consider any real filter $|F_h|\le1$ with a uniform factorization
bound $K\ge1$. Write $m=n-k$ and order the untested positions as
$1,\ldots,m$. Given $h$, put their question
strings in coherent superposition with amplitudes
$\sqrt{\mu^{\otimes m}(x,y)}$. Keep copies
$\widehat X,X,\widehat Y,Y$ in the computational basis. The hats denote
reference registers. With a pure shared state $\eta$ and local
isometries controlled by the questions, the strategy vector is
\[
 \psi_h=\sum_{x,y}\sqrt{\mu^{\otimes m}(x,y)}
 |x,x,y,y\rangle
 (U_{h_A,x}\otimes V_{h_B,y})\eta .
\]
The four labels are in the order just given. The outputs $E_A,E_B$
include all answer registers and all unused systems. This representation
is general. A mixed resource can be purified locally, and a POVM
$(M_c)_c$ can be applied by the isometry
$v\mapsto\sum_c |c\rangle\sqrt{M_c}\,v$.

Include the independent choice of $C$ in $h$ if it is random.
Let $p_h$ be the original probability of $h$, and let $P$ be the joint
law of the choice, questions and answers before filtering.
Write $\Pi^h_{ab}$ for the projection onto test answers $a,b$ and set
$D_h=\sum_{a,b}F_h(a,b)\Pi^h_{ab}$. Assuming $Z>0$, define
\[
 Z=\E_P F_h(a,b)^2,\qquad
 \phi=\frac1{\sqrt Z}\sum_h\sqrt{p_h}\,|h,h\rangle D_h\psi_h .
\]
Each one-sided reduction traces out a copy of $h$, leaving classical
blocks indexed by $h$. Measuring the questions and answers gives the
tilted law $Q=PF_h^2/Z$, in which the signs disappear. We use $\phi$
only to analyze the strategy. Neither player has to implement $D_h$
or learn the other player's test questions.

Put $R_j=\widehat X_j\widehat Y_j$, $R=R_1\cdots R_m$,
$K_A=H_A X E_A$ and $K_B=H_B Y E_B$, with $H_A,H_B$ the two copies
of $h$. A superscript on a vector denotes its reduced density matrix.

\begin{lemma}[One-sided domination]\label{lem:parents}
There are density matrices $\nu_A$ on $R K_A$ and $\nu_B$
on $R K_B$ satisfying
\begin{equation}\label{eq:domination}
 \phi^{R K_A}\le (K^2/Z)\nu_A,\qquad
 \phi^{R K_B}\le (K^2/Z)\nu_B .
\end{equation}
\end{lemma}
\begin{proof}
To construct $\nu_A$, before filtering append the unit vector
$u_{h,a}$ on Alice's side, controlled coherently by $h,a$, then trace
the appended register and Bob's systems. For fixed $h$, expand
$\psi_h=\sum_j w_j\otimes |j\rangle$ in a basis of Bob's physical
systems reading $b=b(j)$. The vectors $w_j$ include all references.
Write $w_{ja}$ for their projections onto Alice's answer $a$. The
filtered Alice-side vector in column $j$ equals
\[
 K(I\otimes\langle v_{h,b(j)}|)\sum_a w_{ja}\otimes u_{h,a}.
\]
Its outer product is at most $K^2$ times the partial trace of the
outer product before the contraction, by completing $v_{h,b(j)}$
to an orthonormal basis. Sum over $j$ and the classical blocks $h$,
and normalize. Interchanging the players proves the second inequality
using $v_{h,b}$. These are two separate marginal comparisons.
\end{proof}

For states $\rho,\nu$ let
$D(\rho\Vert\nu)=\Tr \rho(\ln\rho-\ln\nu)$ when
$\supp\rho\subseteq\supp\nu$, and $+\infty$ otherwise. Each divergence
in \eqref{eq:domination} is at most
\begin{equation}\label{eq:budget}
 M=2\ln K+\ln(1/Z).
\end{equation}
Indeed $\ln$ preserves positive order, by integrating
$(1+t)^{-1}I-(S+tI)^{-1}$ for $0<t<\infty$ and using inverse
order, with regularization at zero. Nonnegativity of $D$ follows by
expanding in the two eigenbases and applying the scalar log-sum
inequality to the eigenvalues weighted by squared basis overlaps.

The form of $\nu_A$ will let us insert a fresh question. In the trace
over Bob's physical systems, tracing $Y$ forces the same $y$ on both
sides of the density matrix. Bob's two isometries therefore cancel
even though $\widehat Y$ is retained. For fixed $h$ we can purify
$\nu_A$ using the original question amplitudes and a final unit vector
depending only on $(h,x)$. For $\nu_B$ the vector depends only on
$(h,y)$. Thus the comparisons preserve the conditional question laws
without a cost for the sizes of the question alphabets.

\section{Allocating relative entropy and aligning the local states}\label{sec:alignment}
Following Jain \cite[Proposition~3.5 and Lemmas~4.1--4.2]{jain},
we compare each marginal before and after discarding one reference
pair. The difference of relative entropies plays two roles. The
differences sum to at most $2M$, and each controls how closely the
players can describe the same state using their own questions. For
the second step a scalar interpolation on a strip suffices.

\subsection{Ordered restrictions}

In the two comparisons for coordinate $i$, Alice keeps the prefix
$R_{\le i}$ and Bob the suffix $R_{\ge i}$. Thus discarding $R_i$
moves each comparison one step along its own chain of restrictions.
For example, when $m=2$ the two lists of retained references are
$(R_1,R_1R_2)$ for $i=1$ and $(R_1R_2,R_2)$ for $i=2$, in Alice--Bob
order. The overlap $R_i$ remains a reference in both comparisons.
The other registers of $\phi$, apart from $X_i,Y_i$, split into
the workspaces
\[
 \begin{aligned}
 A_i&=(H_A,\widehat Y_{<i},X_{>i},\widehat X_{<i}, X_{<i},E_A),\\
 B_i&=(H_B,Y_{<i},\widehat X_{>i},\widehat Y_{>i}, Y_{>i},E_B).
 \end{aligned}
\]
This regrouping specifies a target. The players will approximate it
from a fresh shared state by local operations. With $q_i$ the law of
the $i$th untested question pair under $Q$, the regrouped vector is
\begin{equation}\label{eq:target}
 \sum_{x,y}\sqrt{q_i(x,y)}\,|x,x,y,y\rangle\,\phi_{xy}^{\,i},
 \qquad \|\phi_{xy}^{\,i}\|=1 \quad(q_i(x,y)>0).
\end{equation}
Here $x,y$ are single questions. Measuring the indicated answers
realizes the $i$th untested marginal of $Q$. When $C$ is random,
the two copies of $h$ identify which physical answer register to read.

Alice's target on $R_i X_i A_i$ is precisely the restriction to
$R_{\le i}K_A$ up to reordering. Use the same restriction of $\nu_A$
as comparison. Bob uses the analogous restriction to $R_{\ge i}K_B$. For $0\le i\le m$ define
\[
 d^A_i=D\!\left(\phi^{R_{\le i}K_A}\,\middle\Vert\,
                       \nu_A^{R_{\le i}K_A}\right),
 \qquad
 d^B_{i+1}=D\!\left(\phi^{R_{>i}K_B}\,\middle\Vert\,
                       \nu_B^{R_{>i}K_B}\right).
\]
Here the same superscript convention denotes restriction of a density
matrix. Discarding $R_i$ gives the respective differences
$b_{A,i}=d^A_i-d^A_{i-1}$ and $b_{B,i}=d^B_i-d^B_{i+1}$ for
$1\le i\le m$. We call these differences the \emph{charges}.
Lemma~\ref{lem:strip} below shows that each is nonnegative. By \eqref{eq:budget},
\begin{equation}\label{eq:allocation}
 \sum_i (b_{A,i}+b_{B,i})\le 2M.
\end{equation}
Indeed the sum is $d^A_m-d^A_0+d^B_1-d^B_{m+1}$. Both $d^A_m$ and
$d^B_1$ are at most $M$, and the subtracted terms are nonnegative.

For each $i$, Alice's comparison on $R_i X_i A_i$ is the reduction of
a vector
\begin{equation}\label{eq:comparison}
 \sum_{x,y}\sqrt{r(x)\mu(y|x)}\,|x,x,y,y\rangle\,\chi_x ,
\end{equation}
where initially $r=\mu_X$ and $\chi_x\in A_i\otimes F$ is a unit
vector. We trace out $Y_i$ and the auxiliary space $F$.
To see this directly, in the prefilter description of $\nu_A$ replace
Bob's controlled isometry by the identity, as justified above. For
$j<i$ keep both hats and $X_j$, and for $j>i$ keep $X_j$ only.
All omitted registers except $Y_i$ can go into $F$, including a copy
of $h$. The other question pairs are independent of $(x,y)$ before
filtering. Removing the $i$th question amplitudes therefore leaves a
unit vector depending only on $x$. Bob's comparison has the reverse
conditional law $\mu(x|y)$.

\subsection{Replacing the retained marginal}
We use root fidelity $\|\sqrt\rho\sqrt\sigma\|_1$. Its square is the
fidelity, so the infidelity of $\sigma$ to a unit vector $v$ is
$1-\langle v|\sigma|v\rangle$. Matching the marginal on $K$ will
let us correct a purification without changing the conditional law
in \eqref{eq:comparison}.

\begin{lemma}[Scalar interpolation]\label{lem:strip}
Let $\rho,\nu$ be states on $R K$ with nested supports as above.
Define $b=D(\rho\Vert\nu)-D(\rho^K\Vert\nu^K)$. For $t\in\mathbb R$ define
\[
 \nu_t=L_t\nu L_t^\dagger,\qquad
 L_t=(\rho^K)^{(1+it)/2}(\nu^K)^{-(1+it)/2}
\]
with operators on $K$ lifted by $I_R$. Powers on kernels are defined as
zero, also at exponent zero. Then $\nu_t^K=\rho^K$, and the root
fidelity satisfies
\[
  \sup_t\|\sqrt\rho\sqrt{\nu_t}\|_1\ge e^{-b/2}.
\]
In particular $b\ge0$.
\end{lemma}
\begin{proof}
Put $A=\rho^K$ and $B=\nu^K$. Tracing $\rho\le c\nu$ for a finite
$c$ gives $\supp A\subseteq\supp B$. In the indicated order the
powers in $L_t$ give $L_t B L_t^\dagger=A$, even if $A$ and $B$
do not commute. Consider
\[
 g(z)=\Tr \!
 \left[\rho^{1-z/2}(\rho^K)^{z/2}(\nu^K)^{-z/2}\nu^{z/2}\right].
\]
Finite spectral expansion makes $g$ analytic and bounded on the strip
$0\le\Re z\le1$. At zero the support projections of $A,B,\nu$ all
fix $\rho$ from either side. Thus $g(0)=1$, and in each differentiated
term cyclicity removes the remaining projections against $\rho$.
The four derivatives give
$2g'(0)=-D(\rho\Vert\nu)+D(A\Vert B)=-b$.
Imaginary powers are contractions, so $|g(it)|\le1$ by trace norm
duality. On the other boundary
\[
 |g(1+it)|\le\|\sqrt\rho L_t\sqrt\nu\|_1
 =\|\sqrt\rho\sqrt{\nu_t}\|_1\le1 .
\]
The two matrices inside the trace norms give the same product with
their adjoints, $\sqrt\rho\,\nu_t\sqrt\rho$. The last inequality is
Hilbert--Schmidt Cauchy--Schwarz. For any positive upper bound $H$
on the right boundary, the maximum modulus principle applied to
$g(z)H^{-z}e^{\delta(z^2-1)}$ on growing rectangles gives
$|g(s)|\le H^s$ for $0<s<1$ after $\delta\downarrow0$.
Taking the right derivative of $\ln|g(s)|$ at zero yields
$-b/2\le\ln H$. We can take $H$ arbitrarily close to the supremum of
the root fidelities, which is at most one.
\end{proof}

\subsection{Local corrections}

Apply Lemma~\ref{lem:strip} to Alice's target in \eqref{eq:target}
and comparison in \eqref{eq:comparison}, with $R=R_i$ and $K=X_i A_i$.
Choose one $t$ for this comparison so that the root fidelity is within
arbitrary slack of the supremum. Both $K$-marginals are block diagonal
in $x$, so $L_t$ acts by an $x$-controlled map. The new purification
still has form \eqref{eq:comparison}, now with $r=q_{i,X}$ because
the $K$-marginals agree.

The correction on Bob's side must depend only on $y$. Choosing a
polar unitary separately for each $(x,y)$ could require him to know
$x$. Instead, both reduced states are block diagonal in $\widehat Y_i$,
and each $y$-block retains coherence across $x$. After padding, we
can maximize the overlap for that entire block by a single unitary
$W_y$ on the purifying workspace. Indeed, for coefficient matrices
$S,T$ of two purifications the singular value decomposition gives
$\max_U\Re\Tr(S^\dagger T U)=\|S^\dagger T\|_1$.
By polar decomposition this is the root fidelity of $SS^\dagger$
and $TT^\dagger$. Root fidelities add over the blocks.

For fixed $i$ we henceforth suppress $i$ in the vectors and charges.
We keep the subscript on the question law $q_i$. Use $\chi_x$ for
the normalized local vector after replacement, and $\zeta_y$ for
the corresponding vector on Bob's side.
The squared distance between the two purifications after correction
is at most $2(1-e^{-b_A/2})\le b_A$ up to arbitrarily small slack.
On each $(x,y)$ block the difference between the two norms is at most
the distance between the vectors. Hence changing the weights from
$\sqrt{q_{i,X}(x)\mu(y|x)}$ to $\sqrt{q_i(x,y)}$ at most doubles
the total distance.
We obtain, with arbitrary slack understood,
\begin{equation}\label{eq:align}
 \begin{aligned}
 \E_{q_i}\|(I\otimes W_y)\phi_{xy}-\chi_x\|^2&\le4b_A,\\
 \E_{q_i}\|(U_x\otimes I)\phi_{xy}-\zeta_y\|^2&\le4b_B .
 \end{aligned}
\end{equation}
The second estimate uses Bob's comparison. After common padding,
$u_x=(U_x\otimes I)\chi_x$ and $v_y=(I\otimes W_y)\zeta_y$ live on
the same space. The descriptions $u_x$ and $v_y$ depend only on $x$
and $y$, respectively. Each is close to $(U_x\otimes W_y)\phi_{xy}$,
so the squared triangle inequality gives
\begin{equation}\label{eq:distance}
 \E_{q_i}\|u_x-v_y\|^2\le8(b_A+b_B).
\end{equation}

\section{Smooth correlated sampling with finitely many trials}\label{sec:sampling}
Alice knows $u_x$ and Bob knows $v_y$. They must prepare a common
state by local operations, without exchanging these descriptions.
The same locality constraint applies to the choice of a trial. Each
player keeps the first local success. The analysis
will bound the probability that the two choices differ. We give the
argument for Song's smooth sampling estimate
\cite[Lemma~4.1 and Remark~4.2]{song}, in the form recorded by Jain
\cite[Fact~2.22]{jain}, building on the trials of Dinur, Steurer and
Vidick \cite[Section~5]{dsv}.

\subsection{Positive coefficient matrices}
Identify a bipartite vector $\sum_{j,k}S_{jk}|j,k\rangle$ with $S$.
Local maps $U,V$ act by $S\mapsto USV^T$.
For unit vectors written as coefficient matrices $S_x,T_y$, replace
each by $|S_x|=(S_x^\dagger S_x)^{1/2}$ or $|T_y|$. After padding,
Alice can recover $S_x$ by a local polar unitary. In Hilbert--Schmidt
norm,
\[
 \||S|-|T|\|_2^2\le2\|S-T\|_2^2.
\]
Indeed the absolute value map on self-adjoint matrices is
1-Lipschitz in this norm. Expand both squared differences using
squared overlaps of eigenbases and apply $\bigl||r|-|s|\bigr|\le|r-s|$.
Apply this to the Hermitian dilations with off-diagonal blocks
$S,S^\dagger$ and $T,T^\dagger$ and keep just one diagonal block
of the absolute values.

For positive matrices the players can compare spectral scales
coherently. Interpolating between adjacent scales keeps two nearby
eigenvalues close even when they straddle a grid point.

\begin{lemma}[Sampling positive matrices]\label{lem:sampling}
Let $P_x,Q_y$ be two finite families of positive coefficient matrices
of Hilbert--Schmidt norm one on a common space. Write
$D_0=\E_{q_i}\|P_x-Q_y\|_2^2$. For any $\eta>0$ the players,
given only their own question, can use a finite shared resource to
produce a state with mean infidelity at most $252\sqrt{D_0}+\eta$
to the vector with coefficient matrix $P_x$.
\end{lemma}
\begin{proof}
Write $P=P_x$, $Q=Q_y$. Choose $0<h\le1/2$.
Let $\tau_j=e^{-jh}$ on a finite consecutive
interval of integer indices extending above and below all positive
eigenvalues under consideration. Negative indices allow eigenvalues
larger than one in \secref{sec:commuting}. For $\lambda\in[\tau_{j+1},\tau_j]$ take
\[
 w_\lambda=\cos(\pi r/2)e_j+\sin(\pi r/2)e_{j+1},\qquad
 r=(-\ln\lambda)/h-j .
\]
This is consistent at endpoints. Set $w_0=0$. With
$D_\tau=\operatorname{diag}(\tau_j)$, write $g_\lambda=D_\tau w_\lambda$.
We have
\begin{equation}\label{eq:windows}
 \|g_\lambda-\lambda w_\lambda\|\le2h\lambda,\qquad
 \lambda\|w_\lambda-w_\xi\|\le \pi|\lambda-\xi|/h .
\end{equation}
The first inequality follows from $e^h-1\le2h$. For
$|\lambda-\xi|\le\lambda/2$ and $\lambda>0$, use the curve's speed
$\pi/(2h)$ in log scale and
$|\ln(\xi/\lambda)|\le2|\lambda-\xi|/\lambda$. Otherwise use
$\|w_\lambda-w_\xi\|\le2$ and $4h\le2<\pi$.

One trial uses the normalized vector with coefficient matrix
$(D_\tau\otimes I)/\|D_\tau\otimes I\|_2$ on a scale register and
the common matrix space.
Alice's success operator sends $w_\lambda\otimes e$ to $e$ on
each positive eigenspace of $P$ and vanishes on the orthogonal
complement. Bob uses the conjugate operator for $Q$. These are
contractions and may be completed to two-outcome measurements.
The parties use fresh independent trials and each keeps the first
local success. They never compare indices.

For the calculation fix the questions. Write
$P=\sum_i\lambda_i E_i,\ Q=\sum_j\xi_j F_j$ with spectral projections,
including the kernels, and $c_{ij}=\Tr (E_i F_j)\ge0$.
In coefficient notation the two success maps act on the left by
$\sum_i w_{\lambda_i}^T\otimes E_i$ and on the right by
$\sum_j w_{\xi_j}\otimes F_j$. Suppress the common normalization in
all trial masses. The unnormalized joint success matrix is
\[
 J=\sum_{ij} m_{ij}E_i F_j,\qquad
 m_{ij}=w_{\xi_j}^{\,T} g_{\lambda_i}.
\]
The matrices $E_i F_j$ are mutually Hilbert--Schmidt orthogonal, with
squared norms $c_{ij}$. Alice's mass is
$A=\sum_{ij}c_{ij}\|g_{\lambda_i}\|^2\ge e^{-2h}$ and Bob's $B$
has the analogous formula. The union mass is
$H=A+B-\|J\|_2^2\ge e^{-2h}$. With
$D_{xy}=\|P-Q\|_2^2=\sum c_{ij}(\lambda_i-\xi_j)^2$, each of
\[
 \|J-P\|_2^2,\qquad A-\|J\|_2^2,\qquad B-\|J\|_2^2
\]
is at most $8h^2+20D_{xy}/h^2$. Indeed, for positive $\xi$,
both $|w_\xi^Tg_\lambda-\lambda|$ and the distance from $g_\lambda$
to the span of $w_\xi$ are bounded by
$\|g_\lambda-\lambda w_\xi\|\le2h\lambda+\pi|\lambda-\xi|/h$
by \eqref{eq:windows}. For $\xi=0$ the corresponding two quantities are
$\lambda$ and $\|g_\lambda\|$, both within the same bound.
Square, use $2\pi^2<20$, sum, and interchange roles for Bob.

For the analysis, stop at the first trial on which either player
succeeds. Summing the geometric series gives mismatch probability
$(A+B-2\|J\|_2^2)/H$. Count a mismatch as infidelity one.
A joint success leaves the
normalized vector $J/\|J\|_2$ if $J\ne0$, and its contribution to
infidelity is at most $\|J-P\|_2^2/H$ by orthogonal projection onto
the complement of $P$.
Thus average infidelity is at most
\[
 3e^{2h}(8h^2+20D_0/h^2)
 \le 252\sqrt{D_0}\quad\text{when }0<h=D_0^{1/4}\le1/2 .
\]
When $D_0>1/16$ the trivial bound one suffices. At $D_0=0$ take $h$
arbitrarily small. For each fixed $h$ both local success probabilities
are bounded below by $e^{-2h}/\|D_\tau\otimes I\|_2^2>0$.
Finitely many trials with arbitrary fallback therefore suffice,
uniformly over the finite question sets.
\end{proof}

\subsection{Returning to the target state}
Take $S_x,T_y$ to be the coefficient matrices of $u_x,v_y$ from \eqref{eq:distance}
and $P_x=|S_x|$, $Q_y=|T_y|$. Then $D_0\le16(b_A+b_B)$ up to slack.
Apply Lemma~\ref{lem:sampling}, perform Alice's polar
unitary and undo $U_x,W_y$. Changing the pure target from $u_x$
to $(U_x\otimes W_y)\phi_{xy}$ increases the square root of the
infidelity by at most their vector distance. Indeed for a pure output
this follows by subtracting the rank-one target projections, whose
operator-norm difference is at most the vector distance, and the
mixed version follows by the Euclidean triangle inequality on an
ensemble. Squaring with $(r+s)^2\le2r^2+2s^2$ and using \eqref{eq:align}, the
mean infidelity $e_i$ to the conditional vectors $\phi_{xy}^{\,i}$ in
\eqref{eq:target}, averaged under $q_i$, obeys
\[
 e_i\le 2016\sqrt{b_A+b_B}+8b_A
       \le2048\sqrt{b_A+b_B}\quad(b_A+b_B\le1).
\]
For $b_A+b_B>1$ use $e_i\le1$. Each prescribed positive slack
requires only finitely many trials. Averaging and letting the slack
tend to zero gives
\begin{equation}\label{eq:error}
 \bar e=\frac1m\sum_i e_i\le2048\sqrt{2M/m}
\end{equation}
by \eqref{eq:allocation} and Cauchy--Schwarz.

\section{Extracting a strategy for fresh questions}\label{sec:extraction}

The sampler was analyzed under $q_i$, whereas the referee draws a
fresh pair from $\mu$. To bound the cost of changing the law, let
$A_0$ denote the mean untested rejection probability under $Q$.
Since $Q/P=F_h^2/Z\le1/Z$, we have $D(Q\Vert P)\le\ln(1/Z)$.
Under $P$ the ordered untested pairs have law $\mu^{\otimes m}$,
even when $C$ is random, since the order depends only on $C$.
Consequently
\[
 \sum_i D(q_i\Vert\mu)\le\ln(1/Z).
\]
Indeed, first marginalize to the untested pairs by the log-sum
inequality. Their divergence to the product law is the displayed sum
plus their nonnegative divergence to the product of their own marginals.

The players share a uniform index $i$, use the sampler for that coordinate
and read the designated answers. Complete each local map arbitrarily on questions
of zero local marginal. This defines the strategy also on pairs
of zero $q_i$-mass with positive $\mu$-mass. For each answer
measurement let $T$ be its rejecting effect at the given pair of
questions. For any $0\le T\le I$,
\[
 \sqrt{\Tr (T\sigma)}
 \le\sqrt{\langle v|T|v\rangle}
    +\sqrt{1-\langle v|\sigma|v\rangle}.
\]
For a pure output split it into its component along $v$ and its
orthogonal component before applying $\sqrt T$. Average by the
Euclidean triangle inequality for a mixed output. Use the same
inequality over $(i,x,y)$, first under $q_i$, then changing the
square-root weights from $\sqrt{q_i}$ to $\sqrt\mu$. The latter
change costs at most $\sqrt{\ln(1/Z)/m}$ since
$\sum(\sqrt p-\sqrt r)^2\le D(p\Vert r)$ by $-\ln s\ge1-s$
applied to $s=\sqrt{r/p}$. The legal strategy on fresh questions
must lose with probability at least $\varepsilon$. Letting all slacks
go to zero gives
\begin{equation}\label{eq:extraction}
 \begin{aligned}
 \sqrt\varepsilon&\le\sqrt{A_0}+\sqrt{\bar e}+\sqrt{\ln(1/Z)/m},\\
 \varepsilon&\le3A_0+6144\sqrt{2M/m}+3\ln(1/Z)/m .
 \end{aligned}
\end{equation}

\section{The distribution-independent exponent}\label{sec:parameters}
\begin{proof}[Proof of \thmref{thm:main} for $\cq$]
For $\varepsilon=0$ the bound is one. Suppose $\varepsilon>0$ and
the threshold bound fails at length $n_0$. A strict violation by the
supremum gives an individual strategy witnessing it. Run $j$
independent copies of this strategy on consecutive blocks. If all
blocks meet the threshold, the total number of losses is at most
$j\lfloor\varepsilon n_0/12288\rfloor\le
\lfloor\varepsilon jn_0/12288\rfloor$. Hence for arbitrarily large
$n=jn_0$ there are strategies with
\[
 p=\Pr\{\text{total losses}\le\varepsilon n/12288\}
    > \exp(-rn),\qquad r=2^{-48}\varepsilon^{5/2}/L .
\]
Work along these lengths. Set
\[
 k=\lfloor n/2\rfloor,\quad m=n-k,\quad
 \alpha=\varepsilon/256,\qquad
 d=\lceil2^{-40}\varepsilon^2 n/L\rceil .
\]
Choose $C$ uniformly and independently of the entire measured
transcript. Use \eqref{eq:polynomial}. If the threshold event holds, then
$t_h\le\alpha/16$ since $k\ge n/3$. For such $t$,
\[
 \operatorname{arcosh}z(t)
 =2\operatorname{artanh}\sqrt{(\alpha-t)/(1-t)}
 \ge 2\sqrt{15\alpha/16},
 \qquad \operatorname{arcosh}z(0)
\le 2\sqrt\alpha/(1-\alpha).
\]
The two angles differ by at most $\sqrt\alpha/4$ since
$2/(1-\alpha)-2\sqrt{15/16}<1/4$. For $u\ge0$ we have
$e^u/2\le\cosh u\le e^u$. Squaring the ratio of hyperbolic cosines
in \eqref{eq:polynomial} and keeping just the threshold event gives
\begin{equation}\label{eq:normalizer}
 Z\ge(p/4)\exp(-d\sqrt\alpha/2).
\end{equation}
For the all-win event alone the simpler $Z\ge p$ suffices.

To control the remaining transcripts we need randomness only in the
choice of $C$. Fix the entire transcript, allowing arbitrary dependence
among its losses. If its loss fraction is $\theta\ge2\alpha$, then
$\E_C 2^{-kt_h}\le(1-\theta/2)^k$.
The left side is the mean product of $k$ distinct entries drawn from
a list of ones and halves. At fixed sum this is maximized by equal
entries, since averaging a largest and a smallest entry increases
their product and preserves their sum in the elementary symmetric
polynomial. Repeated averaging converges to equality by decrease
of the sum of squared deviations. Markov's inequality now gives
the bound, since
\[
 \Pr_C\{t_h<\alpha\}
 \le 2^{k\alpha}(1-\theta/2)^k
 \le e^{-(1-\ln2)k\alpha}\le e^{-k\alpha/4}.
\]
On $t_h\ge\alpha$ apply \eqref{eq:decay}.
On transcripts with $\theta<2\alpha$ the untested loss fraction is
at most $4\alpha$. Thus
\begin{equation}\label{eq:rejection}
 A_0\le4\alpha+
 \frac{e^{-k\alpha/4}+4 e^{-4d\sqrt\alpha}}{Z}.
\end{equation}
Both error terms vanish after division by $Z$. Indeed,
$d\sqrt\alpha/n\to16r$, and \eqref{eq:normalizer} implies
that $\limsup n^{-1}\ln(1/Z)$ is at most $9r$. The two decay rates in the numerator
tend to $\varepsilon/2048$ and $64r$, respectively, both larger
than $9r$. Equations \eqref{eq:factor} and \eqref{eq:budget} give
\[
 \limsup M/n\le 6\cdot2^{-40}\varepsilon^2+9r
                \le 7\cdot2^{-40}\varepsilon^2.
\]
Dividing the second inequality of \eqref{eq:extraction} by
$\varepsilon$, using $m\ge n/2$ and taking upper limits would give
\[
 1\le 12/256+12288\sqrt7\,2^{-20}+54\cdot2^{-48}<1 .
\]
This excludes a violation at any length. The all-win event is
contained in the threshold event, which proves \eqref{eq:main}.
\end{proof}

\section{Structural conditions for a quadratic rate}\label{sec:structural}
The following estimates use the single-game gap in the model under
consideration. The finite-dimensional proofs below extend to $\cqc$
by \thmref{thm:transfer}.

\subsection{Disjoint-block predicates}\label{sec:blocks}

Call a predicate \emph{disjoint-block} if its accepting answer graph
is a union of vertex-disjoint complete bipartite graphs, allowing
isolated vertices. This includes partial projections.

\begin{proposition}[Disjoint blocks]\label{prop:blocks}
If every supported question pair has a disjoint-block predicate, then
\begin{equation}\label{eq:blocks}
 \omega^{\model}(G^{\otimes n})\le\exp(-2^{-40}\varepsilon^2 n).
\end{equation}
\end{proposition}
\begin{proof}
Give each answer vertex the basis vector of its component, with a
distinct unused label for each isolated vertex. The inner product
is exactly the acceptance indicator. Tensoring over $C$ therefore
gives the all-win test with $K=1$, independent of $|C|$.
Take $F$ to be this exact test indicator, $k=\lfloor n/2\rfloor$
and $\alpha=\varepsilon/256$. If \eqref{eq:blocks} fails, pass to arbitrarily long
block products as before. Now $M=\ln(1/Z)\le 2^{-40}\varepsilon^2 n$,
and in \eqref{eq:rejection} only the sampling tail $e^{-k\alpha/4}/Z$ remains. Its
limit is zero. The right side of the second inequality of
\eqref{eq:extraction}, divided by $\varepsilon$, has
upper limit at most $12/256+12288\cdot 2^{-20}+6\cdot2^{-40}<1$.
\end{proof}
This recovers the quadratic rate proved by Sandhu
\cite[Theorem~A]{sandhu}. A game dominated pointwise by a disjoint-block
game also satisfies \eqref{eq:blocks} with the dominating game's own gap.

\subsection{The spectral gap within support components}\label{sec:spectral}

Let $j$ index the connected components of the bipartite support of
$\mu$, with masses $\mu(j)$. Condition $\mu$ on component $j$ and
let $\rho_j$ be the maximal correlation of two real
centered functions of the respective questions, normalized to have
variance one. Take $\rho_j=0$ if a side has no such function.
Put $\lambda=1-\max_j\rho_j$. In a finite connected component a
maximizer exists when the function spaces are nontrivial. Equality
in Cauchy--Schwarz at correlation one would identify a common
nonconstant function on the component, which is impossible. Hence
$0<\lambda\le1$.

\begin{proposition}[Spectral estimate]\label{prop:spectral}
For any predicate and any strategy in either model,
\begin{equation*}\tag{17a}\label{eq:spectral}
 \Pr\{\text{losses}\le\varepsilon n/12288\}
 \le\exp\!\left(-2^{-26}\lambda\varepsilon^{3/2}n/L\right).
\end{equation*}
Consequently $\lambda\ge\sqrt\varepsilon$ gives a quadratic rate for
arbitrary predicates.
\end{proposition}
For a fixed question law the power is $3/2$ with a law-dependent constant.
There is no uniform positive lower bound on $\lambda$. For uniform binary
marginals and crossover probability $0<t\le1/2$, the value is $2t$.
Indeed, on each side the centered space is spanned by the sign of the
bit, and the sign correlation is $1-2t$.

\begin{proof}
The component containing a fresh question pair is known to both
players. This common information lets them replace the sampler by
a shared state chosen for the component. We give the variance argument,
which applies the component averaging idea of OpenAI
\cite[Section~5]{openai} and Goel \cite[Section~5]{goel} to the
descriptions from the polynomial test. For Hilbert space vectors
$u_x,v_y$ we have
\[
 \E_\mu\|u_x-v_y\|^2
 \ge\lambda\sum_j\mu(j)
\left(\operatorname{Var}_j u+\operatorname{Var}_j v\right).
\]
Here $\operatorname{Var}_j u=\E_j\|u_x-\E_j u_x\|^2$ and similarly
for $v$. Regard the space as real and expand around the two component
means. In an orthonormal basis, maximal correlation and
Cauchy--Schwarz bound the centered cross term by
$2\rho_j\sqrt{\operatorname{Var}_j u\,\operatorname{Var}_j v}$.
Use $2ab\le a^2+b^2$ and discard the nonnegative squared distance
between the means.

Use \eqref{eq:align}--\eqref{eq:distance}, with arbitrary unit descriptions for missing questions.
Averaging over $i$ and now over \emph{fresh} inputs,
\[
 \E_{i,\mu}\|u_x-v_y\|^2
 \le 2\E_{i,q_i}\|u_x-v_y\|^2+
     8m^{-1}\sum_i D(q_i\Vert\mu)
 \le 40 M/m .
\]
Here the change of square-root weights costs at most twice their
Euclidean distance since both descriptions have norm one.
Before play the parties choose a shared uniform $i$. For each
component, they independently sample $x'$ from its conditional
$X$-law and share the state $u_{x'}$. The finitely many resources
can be tensored in either model. On receiving their questions the
players select the same component. There $x,x'$ are independent with
the same law, so the mean squared distance from $u_{x'}$ to $u_x$
is twice the component variance of $u$. Averaged over $i$ and the
components, it is at most $80M/(\lambda m)$. The players undo their
local corrections and read the designated answers.

To compare losses, start with the corrected $u_x$ under $q_i$.
By \eqref{eq:align} changing from the target to this vector costs at most
$\sqrt{8M/m}$ in root mean rejection. Changing its weights to $\mu$
costs at most $\sqrt{M/m}$. Replacing it under $\mu$ by the component
resource adds at most $\sqrt{80M/(\lambda m)}$ by the preceding
variance bound. We obtain
\[
 \sqrt{\varepsilon}\le\sqrt{A_0}+\sqrt{8M/m}+\sqrt{M/m}
                       +\sqrt{80M/(\lambda m)}.
\]
Squaring and using $\lambda\le1$ gives
\[
 \varepsilon\le 4A_0+356 M/(\lambda m).
\]
Repeat \secref{sec:parameters} with $d=\lceil2^{-18}\lambda\varepsilon n/L\rceil$
and $r=2^{-26}\lambda\varepsilon^{3/2}/L$. Again
$d\sqrt\alpha/n\to16r$ and $\varepsilon/2048>9r$.
Thus $\limsup A_0\le4\alpha$ and
$\limsup M/n\le7\cdot2^{-18}\lambda\varepsilon$. The resulting
inequality $1\le16/256+356\cdot14\cdot2^{-18}<1$ is impossible.
\end{proof}

\subsection{Small probability of non-block predicates}\label{sec:sparse}

Let $\beta$ be the probability of a question pair whose accepting
graph fails the disjoint-block condition.

\begin{proposition}[Mixed predicates]\label{prop:mixed}
For $\varepsilon>0$ put $b=\max\{\beta,\varepsilon\}$. In either model,
\begin{equation*}\tag{17b}\label{eq:mixed}
 \Pr\{\text{all wins}\}
 \le\exp\!\left(-2^{-49}\frac{\varepsilon^2 n}{L}
                   \sqrt{\frac{\varepsilon}{b}}\right).
\end{equation*}
Thus $\beta\le C\varepsilon$ yields a rate of at least
$2^{-49}\varepsilon^2/(L\sqrt{\max\{C,1\}})$ even for arbitrarily
small component spectral gap.
\end{proposition}
\begin{proof}
Use the same random half of the coordinates. Write $J$ for the number of
non-block positions tested. Set the filter to zero when $J>2bk$.
Otherwise multiply the exact all-win mask on the disjoint-block tests
by \eqref{eq:polynomial} on the other $J$ tests, using their own empirical loss fraction,
$\alpha'=\varepsilon/(512b)$ and
$d=\lceil2^{-40}\varepsilon^2 n/L\rceil$. For $J=0$ omit the second
factor. The bound on $K$ in \eqref{eq:factor} holds since the exact factor has
bound one. Before conditioning on any wins, $J$ has the binomial
law with parameters $k,\beta$. Thus
\[
 \Pr\{J>2bk\}\le 2^{-2bk}(1+\beta)^k\le e^{-bk/4}.
\]
If the proposed rate $r=2^{-49}\varepsilon^2
\sqrt{\varepsilon/b}/L$ fails, block powers give all-win probability
$p>e^{-rn}$. Every all-win transcript with $J\le2bk$ passes with
unit amplitude, so $Z\ge p-e^{-bk/4}$ regardless of the dependence
between $J$ and winning. Since $bk/(4n)\to b/8>r$, we obtain
$\limsup n^{-1}\ln(1/Z)\le r$.

For a fixed transcript of loss fraction at least
$2\alpha$, with $\alpha=\varepsilon/256$, the sampling estimate
of \secref{sec:parameters} again applies to \emph{all} tests. If the test loss
fraction is at least $\alpha$ and the filter is nonzero, every
test loss is on the non-block part. Thus $J>0$ and its own loss
fraction is at least $\alpha k/J\ge\alpha'$. Consequently \eqref{eq:rejection}
holds with the same first tail and second tail $4e^{-4d\sqrt{\alpha'}}$.
Both tails vanish after division by $Z$, since
$d\sqrt{\alpha'}/n\to\sqrt{512}\,r$ and $\varepsilon/2048>r$.
The upper bound on $M/n$ and the contradiction in
\secref{sec:parameters} now give \eqref{eq:mixed}.
\end{proof}

\paragraph{Dependence on the alphabet.}
For fixed $q$, the quadratic consequence when $\beta\le C\varepsilon$
already follows from Sandhu \cite[eqs.~(5.2) and~(6.4)]{sandhu}.
Use unit loads on block questions. On every other question, partition
the winning pairs into stars centered on the smaller answer alphabet,
choosing the same side throughout. Each center belongs to at most
one star, and each opposite vertex to at most $q$. Thus one mean
load is at most one and the other at most $1+(q-1)\beta$. This gives
\[
 \kappa\le\tfrac12\ln(1+(q-1)\beta)\le\tfrac12(q-1)C\varepsilon,
 \qquad
 \frac{2^{-75}\varepsilon^3}{\varepsilon+\kappa}
 \ge\frac{2^{-75}\varepsilon^2}{1+C(q-1)/2}.
\]
In the same regime \eqref{eq:mixed} has denominator
$(1+\ln q)\sqrt{\max\{C,1\}}$ in the quadratic estimate. Thus for
fixed $C$ the dependence on a growing alphabet is logarithmic.
For larger $\beta$, the factor $\sqrt{\varepsilon/\beta}$ describes
the transition to the unrestricted power $5/2$.

\subsection{Comparison with the nonsignaling gap}\label{sec:ns}

For comparison, let $\varepsilon_{\mathrm{ns}}$ be the gap against all
nonsignaling answer tables. In this model the answer marginal of each
player depends only on that player's question. Every commuting strategy
has this property even on full question strings. Here one can use the
all-win event itself, following Holenstein \cite[Section~9]{holenstein}.

For a nonsignaling repeated table with all-win probability $p>0$, let
$Q$ be its measured law conditioned on all wins, $P$ the original law,
and $R=\ln(1/p)$. Then $D(Q\Vert P)=R$. In the marginal on
$X^n,Y^n,B^n$, the original conditional law of $X^n$ given
$Y^n,B^n$ is $\prod_i\mu(X_i|Y_i)$. The chain rule, convexity and
dropping conditioning information give
\[
 \sum_i D(Q_{X_iY_iB_i}\Vert Q_{Y_iB_i}\mu_{X|Y})\le R.
\]
In the $i$th chain term the conditional law given $X_{<i},Y^n,B^n$
is compared with $\mu(\cdot|Y_i)$. Averaging down to $Y_i,B_i$ can
only decrease the divergence. Interchanging the players gives the
corresponding sum for Alice, and marginalization to the question
pairs gives $\sum_i D(Q_{X_iY_i}\Vert\mu)\le R$.

For example, the $i$th term for Bob decomposes as
\[
 D(Q_{X_iY_i}\Vert Q_{Y_i}\mu_{X|Y})+
 \E_{Q_{X_iY_i}}D(Q_{B_i|X_iY_i}\Vert Q_{B_i|Y_i}).
\]
The second term controls the average cost of correcting his answer
law. The same reasoning applies to Alice.

At each position and pair of questions, start with the conditional
joint answer law under $Q$. Change each answer marginal to the
corresponding $Q(A_i|X_i)$ or $Q(B_i|Y_i)$ by coupling, preserving
the common mass and independently resampling the residual mass.
This can be done for both answers on the same draw, at a loss bounded
by the sum of the two total variation distances. Fill zero-weight
pairs with a product of the desired marginals, choosing missing local
laws arbitrarily. The result is nonsignaling by construction.
Total variation is at most the Euclidean distance between the square
roots of the two laws by Cauchy--Schwarz, hence at most the square
root of their divergence. Changing back to $\mu$ costs at most one
more such term. Thus a uniformly random coordinate gives
$\varepsilon_{\mathrm{ns}}\le 3\sqrt{R/n}$, or
\[
 p\le e^{-\varepsilon_{\mathrm{ns}}^2 n/9}.
\]
This gives a quadratic estimate in either quantum gap if the
nonsignaling gap is bounded below by a fixed positive multiple of it.
CHSH already has $\varepsilon_{\mathrm{ns}}=0$ and positive quantum gap,
since a uniform local bit coupled to its partner with prescribed parity
is nonsignaling.

\section{The line game and CHSH}\label{sec:benchmarks}
With binary answers, a uniform rate cannot have gap power below two.
The line game shows why, and its optimal one-copy gap will also give
the local preparation obstruction in \secref{sec:preparation}.
CHSH illustrates the other extreme, exact multiplicativity even for
commuting strategies.

\subsection{The binary line game}\label{sec:line}
We use the game of Kempe and Regev \cite[Definition~3.1]{kr},
with answers relabeled $0,1$. The uniformly distributed
pairs are $(j,j)$ for $1\le j\le m$ and $(j,j+1)$ for $1\le j<m$,
where $m\ge2$. The first loop requires $00$, the last $11$, and all
other pairs require equality.

Any commuting strategy is nonsignaling since the other player's
POVM sums to the identity. Write $p_j,r_j$ for the probabilities of
answer one at Alice's and Bob's vertices. The sum of the loss
probabilities over edges is at least
\[
 p_1+\sum_{j=1}^{m-1}|p_j-r_{j+1}|
     +\sum_{j=2}^{m-1}|r_j-p_j|+1-r_m\ge1 .
\]
These differences form the path from $0$ through $p_1,r_2,p_2,\ldots,r_m$
to $1$. The constant-zero strategy loses just the last loop, proving
the exact gap $1/(2m-1)$.

Here is a direct repeated strategy with rational parameters. Set
$s_j=(j-1)/(m-1)$ and
\[
 u_j=\frac{(1-s_j^2,\,2s_j)}{1+s_j^2}.
\]
Use the squares of the entries for a bit distribution at $j$.
For a question string use the product law of these distributions.
On each independent trial the players share a uniform candidate word
and a uniform number in $[0,1]$. Each takes the first word whose local
probability is at least that number. For respective laws $P,Q$, the
probability that the first trial accepted by either is accepted by
both is
\[
 \frac{\sum_w\min(P_w,Q_w)}{\sum_w\max(P_w,Q_w)}
 \ \ge\ \frac14\left(\sum_w\sqrt{P_w Q_w}\right)^2
\]
by Cauchy--Schwarz and $\sum\max\le2$. This suffices for victory since
the endpoints are deterministic. Finite truncations approach this
success, or one can fix a shared random tape by averaging over the
finitely many inputs.

The affinity $\sum_w\sqrt{P_wQ_w}$ multiplies over coordinates.
If $A$ is the mean of
$\langle u_j,u_\ell\rangle$ on one random edge, the success is at least
$A^{2n}/4$ by Jensen. Directly
\[
 1-\langle u_j,u_\ell\rangle
 =\frac{2(s_j-s_\ell)^2}{(1+s_j^2)(1+s_\ell^2)},\quad
 A\ge1/2,\quad 1-A\le\frac{2}{(m-1)(2m-1)}
 \le \frac{8}{3m^2}.
\]
Thus $-\ln A\le2(1-A)$ and, for $n\ge m^2$, the success is at least
$\exp(-13n/m^2)$, since $32/3+\ln 4<13$. This gives the scale in
\cite[Theorems~3.2 and~4.4]{kr}. The restriction on $n$ matters. A uniform lower bound
$\exp(-O(n/m^2))$ at $n=1$ would contradict the exact gap.
With binary answers the example excludes any universal upper-bound
power strictly smaller than two.

\subsection{Exact repetition for CHSH}\label{sec:chsh}

Each pair of independent fair bits $x,y$ requires $a\oplus b=xy$.
For an arbitrary commuting strategy on $n$ copies, expand the all-win
indicator as
\[
 2^{-n}\sum_{S\subseteq[n]}(-1)^{\sum_{i\in S}(a_i+b_i+x_i y_i)}.
\]
For fixed $S$ of size $s$, each player's output parity defines a
Hermitian contraction by signing the POVM and summing. Average these
contractions over the unused question bits separately. The question
law is a product, so the signed term has expectation
\[
 2^{-2s}\sum_{u,v\in\{0,1\}^s}(-1)^{u\cdot v}\langle a_u,b_v\rangle
\]
for vectors of norm at most one obtained by applying those contractions
to the shared unit vector. The Walsh matrix $H$ satisfies $H^*H=2^s I$
by cancellation. The two lists of vectors have direct-sum norm at
most $2^{s/2}$. Cauchy--Schwarz therefore bounds the expression by
$2^{-2s}2^{3s/2}=2^{-s/2}$. Summing gives
\[
 2^{-n}\sum_{s=0}^n\binom ns2^{-s/2}=\left(\frac{2+\sqrt2}{4}\right)^n.
\]
Equality follows by independent Bell pairs
$(|00\rangle+|11\rangle)/\sqrt2$, with Alice measuring $Z,X$ and
Bob measuring $(Z+X)/\sqrt2,(Z-X)/\sqrt2$, where
$Z=\operatorname{diag}(1,-1)$ and $X$ exchanges the two basis vectors.
The correlation of two observables on a Bell pair is
$\Tr (A^T B)/2$, giving the four signed correlations
$1/\sqrt2$ after multiplication by $(-1)^{xy}$. This recovers for
CHSH the XOR repetition formula of Cleve, Slofstra, Unger and
Upadhyay \cite{csuu}.

\section{Commuting-operator strategies}\label{sec:commuting}
\begin{theorem}[Transfer to the commuting model]\label{thm:transfer}
For arbitrary commuting POVMs, the threshold estimate of
\thmref{thm:main} and the bounds \eqref{eq:blocks}, \eqref{eq:spectral} and \eqref{eq:mixed} hold
with $\varepsilon=1-\omega^{\mathrm{qc}}(G)$. The two families may act on
any Hilbert space and need only commute across players.
\end{theorem}

At fixed length, success is a linear functional of a finite table of
conditional probabilities. A strict violation would therefore survive
a sufficiently accurate entrywise approximation. We first prove the
bounds for bounded vectors over a finite tracial algebra, keeping the
original commuting gap. Sandhu's finite-tracial reconstruction
\cite[Theorem~C and Sections~4--6]{sandhu} supplies the precedent for
this step. We give the argument for the signed test and the
interpolation of Lemma~\ref{lem:strip}.

We then prove the approximation we need, following Lin
\cite[Definition~3.1 and Theorem~3.2]{lin} and the periodic actions of
Haagerup, Junge and Xu \cite[Section~2]{hjx}. The approximating
algebras have finite traces and may be infinite-dimensional.
Readers taking the modular identities \eqref{eq:modular} as known can
go directly from \secref{sec:tracial} to \secref{sec:approx}.

\subsection{The finite tracial argument}\label{sec:tracial}

Let $N$ be a von Neumann algebra with faithful normal finite trace
$\tau$, normalized by $\tau(1)=1$. Use unnormalized matrix traces
tensored with $\tau$ on amplifications, denoted by $\tr$.
The squared Hilbert norm is $\|S\|_2^2=\tr(S^*S)$. A rectangular
coefficient matrix $S$ with entries in $N$ is a vector, with Alice
acting by left and Bob by right multiplication. These actions commute.
For an initial vector $S\in N$ of norm one, effects $a,b$ give
probability $\tau(S^*aSb)$. Replacing a vector by the column of
$\sqrt{a_j}S$ or the row of $S\sqrt{b_j}$ implements a coherent
measurement. Attaching finite basis registers adds matrix indices.
All constructions through the alignment step use bounded entries.

Three features of the matrix proof need attention here. The density
matrices have entries in $N$, inverse powers may be unbounded on
their supports, and the sampler must give commuting measurements.

\paragraph{Densities and restrictions.}
When all references are on Alice's
side, flatten her indices and the references into rows, and Bob's
into columns. The density is $S S^*$ for the resulting coefficient
matrix. Indeed $\tr(S^*aS)=\tr(aSS^*)$. Moving a finite
register from rows to columns implements the sum of diagonal blocks.
For Bob pass to $S^*$ in the conjugate Hilbert space, which
interchanges the roles and gives density $S^*S$, then conjugate back.
All register relabelings, question amplitudes and filters here are
real. The column argument of \eqref{eq:domination} uses only
$(\sum_j c_j S_j)(\sum_j c_j S_j)^*\le\sum_j S_j S_j^*$
for $\sum_j|c_j|^2\le1$, valid over $N$ by matrix positivity.
The disappearance of the unobserved isometry uses its isometry
identity. Thus \eqref{eq:domination}, the comparison form and the two ordered
restrictions are unchanged.

\paragraph{Relative entropy.}
For bounded densities $\rho\le c\nu$ use
$\tr(\rho\ln\nu)$ by decreasing regularization
$\ln(\nu+sI)$ as $s\downarrow0$. Its negative part is integrable
since on every spectral interval $E$ of $\nu$,
$\tr(\rho E)\le c\tr(\nu E)$ and
$t|\ln t|$ is bounded near zero. The order bound \eqref{eq:budget} follows by
regularization. Nonnegativity follows as in \secref{sec:test} by finite
spectral step approximation, with weights
$\tr(E_iF_j)\ge0$ for spectral projections of the two
operators. One may first regularize both to be invertible. In
particular all telescoping differences are finite.

\paragraph{Interpolation at kernels.}
For a single view, work in the corner
on matching question copies with $(x,y)$ in the support of $\mu$.
Replace each density $\rho$ by $(1-\delta)\rho+\delta\sigma$,
$0<\delta<1$, using the same $\sigma$ for both densities. Take
$\sigma$ diagonal on the allowed pairs with weights $\mu(x,y)$
and normalized identity on the workspace. A purifying copy of $x$
and the normalized identity coefficient matrix on the workspace
give a purification of the form \eqref{eq:comparison}. Concatenating
purifications in orthogonal columns with weights
$\sqrt{1-\delta},\sqrt\delta$ preserves the dependence on $x$ alone.
Both densities are now bounded below on this corner, as are their
retained marginals on the allowed $x$-blocks.
The scalar analytic proof therefore applies with the finite trace,
by bounded functional calculus and trace Cauchy--Schwarz. Marginal
operators act inside the corner by their $x$-blocks. Although the
corner depends on the allowed pairs, these block operators never
change either question.

We check convergence of the relative entropies before removing the
regularization. If
$\nu_\delta=(1-\delta)\nu+\delta\sigma$ and
$0<c_0 I\le\sigma\le C_0 I$ in the corner, compare
$\ln\nu_\delta$ between the logarithms with $\sigma$ replaced by
$c_0I,C_0I$. Against $\rho$ convergence follows from the integrability
just proved. The added term against $\delta\sigma$ is
$O(\delta(1+|\ln\delta|))$. The self-entropy converges by norm
continuity of $t\ln t$ at zero. The same argument applies to the
retained pair. In the concatenated purification the regularized
target converges in vector norm to the old target padded with zero
columns. Thus the blockwise replacement on $x$ gives \eqref{eq:align}
for the original target with arbitrarily small slack.

\paragraph{Polar operations.}
For the local corrections we use the polar construction of Sandhu
\cite[Section~4, eqs.~(4.7)--(4.11)]{sandhu}. If $S,T$ purify two
densities, the polar decomposition of $S^*T$ maximizes their overlap.
By cyclicity and polar decomposition,
$\tr|S^*T|=\|(SS^*)^{1/2}(TT^*)^{1/2}\|_1$.
After padding to square matrices, a polar partial isometry $v$
extends to the unitary
\[
 \begin{pmatrix} v&1-vv^*\\ 1-v^*v&-v^*\end{pmatrix}.
\]
The diagonal entries of its product with its adjoint are identities
and the off-diagonal entries vanish since $vv^*v=v$. This realizes
the required overlap on the original support. The same dilation recovers a matrix
from its absolute value. For $D\ge0$ the bound
$|\tr(DX)|\le\tr(D)\|X\|$ and the polar formula give trace norm
duality. As in the finite-dimensional case, one unitary serves all
questions in a block. Extend earlier operations by the identity on
unused summands when enlarging either side.

\paragraph{Sampling and measurement.}
We use finite first-success trials as in Sandhu
\cite[Appendix~A]{sandhu}. The absolute-value inequality follows by
approximating bounded self-adjoint operators in norm by finite
spectral sums. Approximate the finite list of positive matrices in
the sampler by positive finite spectral sums normalized in 2-norm.
Their pairwise errors and their distances to
the targets converge. In a trial the identity coefficient in the
matrix algebra over $N$ has finite squared norm
$\tr(I)$. Alice uses left spectral projections and
Bob right spectral projections. Thus the joint success vector is
exactly $\sum m_{ij}E_iF_j$, now with
$c_{ij}=\tr(E_i F_j)$. Orthogonality uses traciality
and the two families of orthogonal projections separately, with
no commutation between $E_i$ and $F_j$ required in the algebra.

To implement the trials, take a finite Hilbert tensor product of
independent copies of this left-right representation. Each side
applies its own corrections and answer measurement on its own
first successful copy. All operations commute across sides.
On the event that the first success of either is joint, both use
that same copy. Conditional on that event its vector is the
normalized $J$. A mismatch or exhaustion is charged loss one.
For the estimate, put an orthogonal failure flag on those branches
and let the rejecting effect act as the identity there. The target
has no component on the flag. This construction bounds the actual
loss from above and reproduces the infidelity estimate of
\secref{sec:sampling} in the tracial Hilbert space. The players
never have to determine jointly which branch occurred.

This proves \eqref{eq:extraction} with the commuting gap. Independent
blocks are represented by finite tensor products with product trace,
so the arguments of Sections~\ref{sec:parameters}--\ref{sec:structural}
apply to these strategies.

\subsection{A self-contained Tomita--Takesaki argument}\label{sec:modular}

We prove the two modular identities used in the periodic approximation.
For the resolvent and Fourier approach to the Tomita--Takesaki theorem
compare Hiai \cite[Section~2.1, Theorem~2.2 and Lemmas~2.5--2.8]{hiai}.
Here a positive real parameter in $r+\Delta$ suffices. We use the
spectral theorem, polar decomposition and the weak and strong
operator topologies, with the second inner-product slot linear.
A von Neumann algebra is a unital self-adjoint operator algebra equal
to its bicommutant. For a unital self-adjoint algebra its bicommutant
is its strong closure. Indeed on a finite tuple of vectors the
projection onto the closure of the diagonal algebra orbit is a matrix
over the commutant, so it commutes with the diagonal action of each
bicommutant element. This gives simultaneous strong approximation.
One can approximate the operator and its adjoint together on a fixed
tuple by taking convex combinations of weak approximants, since weak
and norm closures of convex sets agree in a Hilbert space.

\begin{lemma}[Tomita--Takesaki]\label{lem:modular}
Let $M$ be a von Neumann algebra with a cyclic separating unit vector
$\Omega$. The closure $S$ of $x\Omega\mapsto x^*\Omega$ on $M\Omega$
has polar decomposition $J\Delta^{1/2}$, where $J$ is an antiunitary
involution and $\Delta$ is positive and injective. For $D=\ln\Delta$,
\begin{equation}\label{eq:modular}
 J M J=M',\qquad e^{itD}M e^{-itD}=M\quad(t\in\mathbb R).
\end{equation}
\end{lemma}
\begin{proof}
The projection onto $\overline{M'\Omega}$ belongs to $M$ and fixes
$\Omega$, so it is the identity by separation. Conversely, any element
of $M'$ annihilating $\Omega$ vanishes on the dense subspace $M\Omega$.
Thus $\Omega$ is cyclic and separating for $M'$.
On $M\Omega$ take $S_0 x\Omega=x^*\Omega$. This antilinear operator is
closable since its adjoint contains the corresponding operator on
$M'\Omega$. Write $S$ for the closure. In fact $S^*$ is the closure
of the latter operator. To see this, for $\xi\in\operatorname{dom} S^*$
and $\eta=S^*\xi$, define $T(x\Omega)=x\xi$. For $x,y\in M$,
\[
 \langle x\xi,y\Omega\rangle
 =\langle\xi,S_0(y^*x\Omega)\rangle
 =\langle y^*x\Omega,\eta\rangle
 =\langle x\Omega,y\eta\rangle .
\]
Thus $T^*$ contains $y\Omega\mapsto y\eta$. The closure of $T$
commutes with all unitaries in $M$, so its
polar partial isometry and absolute-value spectral projections lie
in $M'$. Cutting the absolute value at height $j$ gives $T_j\in M'$
with $T_j\Omega\to\xi,\ T_j^*\Omega\to\eta$ by the spectral theorem.
This proves the assertion.

The graph of $S$ is invariant under interchange of the entries, so
$S^{-1}=S$. Its polar decomposition is $S=J\Delta^{1/2}$ with
$\Delta=S^*S$ injective, $J$ antiunitary, $J^2=1$ and
$J\Delta J=\Delta^{-1}$, by uniqueness applied to the inverse.
Also $\Delta\Omega=\Omega$, since $S\Omega=S^*\Omega=\Omega$.
Put $D=\ln\Delta$.

\paragraph{Takesaki's resolvent lemma.}

For $a'\in M'$ and $r>0$ we claim that
$y\Omega=(r+\Delta)^{-1}a'\Omega$ for some $y\in M$.
In the convention of Sorce \cite[Lemma~2.6]{sorce} this corresponds
to $z=-r$, since $(r+\Delta)^{-1}=-(z-\Delta)^{-1}$.
Since $\Delta=S^*S$, the resolvent vector is the unique minimizer
over $\xi\in\operatorname{dom}S$ of
\[
 r\|\xi\|^2+\|S\xi\|^2-2\Re\langle \xi,a'\Omega\rangle .
\]
Approximate the minimizer in the graph norm of $S$ by vectors $b\Omega$
with $b\in M$. To obtain a uniform operator bound, write $b=w|b|$
and clip $|b|$ at a fixed $C>\|a'\|/(2\sqrt r)$. This removes
$d=w(|b|-C)_+$ from $b$. Put $\varphi(x)=\langle\Omega,x\Omega\rangle$,
$u=\varphi(|d|)$ and $v=\varphi(|d^*|)$. The scalar inequality
$t^2-\min\{t,C\}^2\ge 2C(t-C)_+$ applied to $|b|$ and $|b^*|$
shows that the quadratic terms decrease by at least $2C(ru+v)$.

For the linear term set $h=|d|^{1/2}$. Since $a'$ commutes with $M$,
$h a' h w^*=|d|w^*a'=d^*a'$. Also $\|h\Omega\|^2=u$ and
$\|h w^*\Omega\|^2=v$. Hence
\[
 |\langle d\Omega, a'\Omega\rangle|
 = |\langle h\Omega, a' h w^*\Omega\rangle|
 \le \|a'\|\sqrt{uv}.
\]
The possible increase $2\|a'\|\sqrt{uv}$ is covered by the decrease
$2C(ru+v)\ge4C\sqrt{ruv}$. The clipped sequence is therefore still
minimizing. At distance $d_0$ from the minimizer the excess is at least
$r d_0^2$, so the clipped vectors converge in norm to the minimizer.
Any weak operator cluster point of the clipped operators represents
the required vector.

\paragraph{The resolvent identity.}
Testing $(r+\Delta)y\Omega=a'\Omega$ on $z\Omega$ gives
$\varphi(z^*a')=r\varphi(z^*y)+\varphi(y z^*)$.
Taking $z^*=b^*c$ shows, for $u=b\Omega,v=c\Omega$,
\[
 \langle u,a'v\rangle
 =r\langle u,S y^* S v\rangle+\langle S y S u,v\rangle.
\]
Move the outer $S$ across the inner products for $u,v$ also in
$\operatorname{dom}S^*$. Using $S^*=J\Delta^{-1/2}$ and
$B=J y^* J$ gives
\begin{equation}\label{eq:forms}
 \langle u,a'v\rangle
 =r\langle\Delta^{-1/2}u,B\Delta^{1/2}v\rangle+
     \langle\Delta^{1/2}u,B\Delta^{-1/2}v\rangle.
\end{equation}
To extend the identity to the joint domain of $\Delta^{\pm1/2}$,
it suffices to show that $(1+\Delta)^{-1}M'\Omega$ is a core for
the joint graph norm. These vectors belong to $M\Omega$ by the
resolvent lemma and to $\operatorname{dom}S^*$ by spectral calculus.
First cut off the spectrum of $D$. For a vector $\xi$ of bounded
$D$-support, approximate $(1+\Delta)\xi$ in the $\Delta^{-1/2}$
graph norm by vectors in $M'\Omega$, a core for $S^*$.
Applying $(1+\Delta)^{-1}$ gives convergence in both graph norms,
since $\Delta^{1/2}(1+\Delta)^{-1}$ is bounded.

\paragraph{Fourier inversion.}
We now invert the form in \eqref{eq:forms}. In the Fourier argument
of Hiai \cite[Lemmas~2.7--2.8]{hiai} the resolvent parameter runs
over an arc. Here $r>0$ varies, so $\ln r$ runs over all frequencies.
The resulting formula is
\begin{equation}\label{eq:fourier}
 B=\frac1{2\sqrt r}\int_{\mathbb R}
 \frac{e^{-it\ln r}}{\cosh(\pi t)}e^{itD}a'e^{-itD}\,dt .
\end{equation}
For spectral values $s,t'$ on the two sides the multiplier in \eqref{eq:forms}
is $r e^{(t'-s)/2}+e^{(s-t')/2}$. Its reciprocal is exactly the Fourier
integral in \eqref{eq:fourier}, using
$\int_{\mathbb R}e^{itu}/\cosh(\pi t)\,dt=1/\cosh(u/2)$.
The last identity follows by shifting the contour up by $i$ and
taking the residue at $i/2$. To justify inversion, compress first to
$|D|\le j$. For a finite spectral step approximation of the compressed
$D$ the scalar calculation inverts the map in both orders, block by
block. Norm convergence on this bounded interval and domination by
the integrable Fourier kernel give the inverse for the compression.
Letting $j\to\infty$ proves \eqref{eq:fourier} weakly.

Since $B\in JMJ$ for every $r$, Fourier uniqueness against any
weak-operator continuous functional vanishing on $JMJ$ gives
$e^{itD}a'e^{-itD}\in JMJ$ for every $t$. Indeed the scalar integrand
before the Fourier phase is continuous and integrable, and a function
with zero Fourier transform has zero convolution with every Gaussian,
hence vanishes. At zero this gives $M'\subset JMJ$. Applying the same
argument to $M'$ with polar data $J,\Delta^{-1}$ gives $M\subset JM'J$.
Together these imply equality, and using both signs of $t$ gives \eqref{eq:modular}.
\end{proof}

\subsection{Finite-table approximation by a Haagerup periodic action}\label{sec:approx}

\begin{proposition}[Finite-table approximation]\label{prop:approx}
Let $(p(a,b|x,y))$ be any finite commuting-operator correlation table.
For every $\eta>0$ there exist a finite von Neumann algebra $N$ with a
faithful normal tracial state $\tau$, an element $S\in N$ with
$\tau(S^*S)=1$, and POVMs $(A^x_a)_a,(B^y_b)_b$ in $N$ such that
\[
  \max_{a,b,x,y}\left|p(a,b|x,y)-\tau(S^* A^x_a S B^y_b)\right|<\eta.
\]
The two POVMs act by left and right multiplication on $L^2(N,\tau)$.
\end{proposition}

\begin{proof}
\emph{Cyclic and separating reduction.}
Start with arbitrary commuting POVMs and a unit vector on a Hilbert space.
A mixed resource can first be purified by extending the Hilbert space
and tensoring each effect with an identity.
Restrict to the closed span of words in the finitely many effects
applied to the vector $\Omega$. This separable subspace reduces the
effects. Let $M$ be the von Neumann algebra generated by Alice's
effects. Compress to the closed
$M$-orbit of the vector, whose projection lies in $M'$. Bob's
compressions form POVMs commuting with the restricted algebra.
We can then compress to the closed orbit of the \emph{new commutant},
whose projection $p$ lies in the new algebra. Bob's effects restrict,
Alice's effects compress to $pMp$, and the vector is cyclic for this
corner and separating there. Indeed $pM\Omega$ is dense in $pH$,
and an element of the corner annihilating $\Omega$ annihilates the
whole commutant orbit. Both compressions preserve every joint
probability since the removed projection next to the vector can be
moved past the other player's effect. Relabel the resulting objects
$M,\Omega,a,b$, with $a\in M,b\in M'$.

\paragraph{The periodic action.}
We construct a periodic action whose fixed algebra has a finite
trace. Its period $\delta$ will go to zero, so we need a separate
algebra for each precision. On the Hilbert sum of copies of the
original space indexed by $j\in\mathbb Z$, put $\Omega_0=\Omega$
in slot zero and zero elsewhere. Represent $a$ in slot $j$ by
$\pi(a)_j=e^{-ij\delta D}a e^{ij\delta D}$, and let $U$ be the
bilateral shift from $j$ to $j+1$. Let $\mathcal R$ be the von
Neumann algebra generated by $\pi(M),U$. Each $b\otimes I$ commutes
with $\mathcal R$ by \eqref{eq:modular}. Denote the diagonal copy of $D$ by $D_0$,
and set $L_0=\operatorname{Arg}(U)/\delta$, using arguments in
$[-\pi,\pi)$. We have
\[
 U\pi(a)U^*=\pi(e^{i\delta D}a e^{-i\delta D}).
\]
The operators $D_0$ and $U$ commute strongly. Conjugation by $e^{itD_0}$
fixes $U$ and preserves $\pi(M)$ by \eqref{eq:modular}. Conjugation by
$e^{itL_0}$ is inner, and at $t=\delta$ its implementing unitary is $U$.
The two actions agree at time $\delta$ on both generators. Hence
$\beta_t=\operatorname{Ad}(e^{it(D_0-L_0)})$ has period $\delta$ on
$\mathcal R$. Write $N$ for its fixed algebra. Then $L_0\in N$, and
$E(T)=\delta^{-1}\int_0^\delta\beta_t(T)\,dt$ is a unital positive
map onto $N$.

\paragraph{A finite trace on the fixed algebra.}
For every $T\in\mathcal R$,
\begin{equation}\label{eq:slots}
 \|T^*\Omega_0\|=\|e^{D_0/2}T\Omega_0\| .
\end{equation}
For finite sums $\sum_j\pi(a_j)U^j$ this follows termwise from
$\|\Delta^{1/2}a_j\Omega\|=\|a_j^*\Omega\|$ and orthogonal slots.
For general $T$, approximate $T$ and $T^*$ simultaneously on
$\Omega_0$ by finite sums and their adjoints as in \secref{sec:modular}.
The equality for differences makes the images under $e^{D_0/2}$
Cauchy, so closedness gives \eqref{eq:slots}. Moreover, the commutant
contains $M'\otimes I$ and the shift accompanied by $e^{-i\delta D}$
on each slot. They generate a dense orbit of $\Omega_0$, which is
therefore separating for $\mathcal R$.

For $T\in N$ apply \eqref{eq:slots} to $e^{-L_0/2}T$. Since $T$ commutes with
the spectral calculus of $D_0-L_0$ and $D_0\Omega_0=0$, we get
\[
 \|T^* e^{-L_0/2}\Omega_0\|
 =\| e^{(D_0-L_0)/2}T\Omega_0\|
 =\|T e^{-L_0/2}\Omega_0\|.
\]
The vector functional of $\xi=e^{-L_0/2}\Omega_0$ on $N$ is therefore
tracial by polarization, faithful by separation and invertibility,
and finite. Write $c=\|\xi\|$ and use its normalization $\tau$.
The map $T\mapsto T\xi/c$ identifies the 2-norm completion of $N$
with $\overline{N\Omega_0}$. Under it $\Omega_0$ is the bounded
coefficient $c e^{L_0/2}\in N$.

\paragraph{Convergence on the distinguished vector.}
It remains to show that averaging moves Alice's effects very little
on $\Omega_0$. For fixed $a$ we claim
$\|(E\pi(a)-\pi(a))\Omega_0\|\to0$ as $\delta\downarrow0$.
Strong continuity controls the action of $e^{itD_0}$ for
$0\le t\le\delta$. The same reasoning would be insufficient for
$L_0$, whose norm grows as $\delta$ shrinks. Instead, put
$s=t/\delta\in[0,1]$. The Fourier coefficients $d_j(s)$
of $e^{is\theta}$ on $[-\pi,\pi)$ satisfy
$|d_j(s)|\le 1/(\pi(|j|-1))$ for $|j|\ge2$ by integration. Both
$\Omega_0$ and $\pi(a)\Omega_0$ are supported in slot zero, so the
quantity $\|[\pi(a),e^{itL_0}]\Omega_0\|^2$ equals
\[
 \sum_j |d_j(s)|^2
 \|(e^{-ij\delta D}a e^{ij\delta D}-a)\Omega\|^2 .
\]
This goes to zero uniformly by the square-summable tail and strong
continuity for fixed $j$. Since $e^{itD_0}$ fixes $\Omega_0$,
\[
 \|(\beta_t(\pi(a))-\pi(a))\Omega_0\|
 \le \|[\pi(a),e^{itL_0}]\Omega_0\|
     +\|(e^{itD}-1)a\Omega\|.
\]
Both terms tend to zero uniformly for $0\le t\le\delta$, so averaging
proves the claim.

\paragraph{Right multiplication for the second player.}
Finally compress each $b\otimes I$ to $\overline{N\Omega_0}$.
The compressed effects commute with left multiplication by $N$
and hence are right multiplications by effects in $N$. Here is a
direct verification for a positive contraction $B$ commuting with the
left action. Put $w=B1$ in the 2-norm completion. Then $Bx=xw$ for
$x\in N$ and
$0\le\langle a,w\rangle\le\tau(a)$ for $a\ge0$, by taking
$x=\sqrt a$. Thus $w=w^*$ by density and traciality. Approximate by
self-adjoint $b_j\in N$ in 2-norm. With $h=(b_j-1)_+$, the upper
bound gives $\|h\|_2^2\le\langle h,b_j-w\rangle$. The lower bound
gives the analogous estimate with $h=(-b_j)_+$ and $w-b_j$.
Thus both tails have 2-norm at most $\|b_j-w\|_2$. Clipping to
$[0,1]$ gives effects converging to $w$ in 2-norm. A weak operator
cluster point in $N$ represents $w$, as one sees by testing against
$N$ on the vector $\xi/c$. This proves the assertion, and
linearity preserves the POVM sums.

Use $E\pi(a)$ as Alice's effects and these compressed effects for
Bob. The joint probabilities converge to
$\langle\Omega,ab\Omega\rangle$, with error bounded by
$\|(E\pi(a)-\pi(a))\Omega_0\|$ since Bob's effects are contractions.
The same $\delta$ works for all entries of the finite table once it
is sufficiently small. Taking $S=c e^{L_0/2}$ gives the stated form.
\end{proof}

\begin{proof}[Conclusion of the proof of \thmref{thm:transfer}]
Fix $n$ and a commuting strategy. An entrywise error of at most
$\eta$ in its repeated table changes the probability of either event
by at most $(|A||B|)^n\eta$. The tracial bound uses the original
single-game commuting gap, independent of $\eta$. Letting
$\eta\downarrow0$ at this fixed length and then taking the supremum
proves both theorems, including for type~III summands.
\end{proof}

\section{Limits of local preparation and uniform factorization}\label{sec:limits}
Two estimates account for the gap between powers $2$ and $5/2$.
A conditional entropy difference $s$ gives preparation infidelity
of order $\sqrt s$, while suppression by $e^{-R}$ costs order
$R/\sqrt\alpha$ in the logarithm of a uniform factorization bound
at fixed alphabet. We show that each dependence can be sharp under
its own hypotheses. The examples concern different objects and do
not give a joint lower bound on the repetition exponent.

\subsection{Local preparation from conditional relative entropies}\label{sec:preparation}
Use the copied questions and comparison states from Sections~\ref{sec:test}--\ref{sec:alignment}.
If $s=b_A+b_B$ is the sum of the two conditional
relative entropy differences, the two players obtain local pure
descriptions with mean \emph{squared} vector discrepancy at most $8s$.
The scalar strip argument gives this directly, without Pinsker's
inequality. The problem is to produce a joint state when each party
knows only one description.

\begin{proposition}[Sharpness of the square root]\label{prop:prepare}
For every $m\ge2$ there is a family of perfectly winning target
vectors on the binary line game, with comparison states satisfying
$0<s\le4/(m-1)^2$, such that any local preparation from a shared
resource has mean infidelity at least $\sqrt{s}/6$.
The same lower bound holds for the probability of losing the game.
\end{proposition}
\begin{proof}
Use the two-component unit vectors $u_x$ of \secref{sec:line}.
Write $c$ for a bit indexing a component. Put $p_x(c)=u_x(c)^2$ and
\[
 \psi_{xy}=\sum_{c=0}^1 u_x(c)|c,c\rangle .
\]
The question law is exactly the original line law. Measuring the two
bits in this family wins every edge. The family depends on the joint
input through $x$ alone, but the second player does not know $x$.

Alice's comparison can be the target itself, giving $b_A=0$.
For Bob use the comparison with the same question amplitudes and
a fixed Bell pair instead of $\psi_{xy}$. For fixed $x$ let
\[
 r_x=\sum_y\sqrt{\mu(y|x)}\,|y,y\rangle .
\]
After tracing Alice, the target is block diagonal in the copy of $x$
with normalized blocks
$|r_x\rangle\langle r_x|\otimes\operatorname{diag}p_x$.
The comparison replaces $p_x$ by the uniform bit law. The supports
are nested, including at the endpoints. After discarding the reference
pair the blocks are instead indexed by $y$, with bit law
$\bar p_y=\E[p_X\mid Y=y]$ and the same uniform comparison.
Subtracting the divergences gives
\[
 b_B=I(X:C\mid Y)
     =\E_{x,y}D(p_x\Vert\bar p_y).
\]
Here $C$ is the random bit with conditional law $p_X$.
For $y=1$ this quantity is zero conditionally. For each other $y$ it is the
equal-weight Jensen--Shannon divergence of $p_{y-1},p_y$. For any
two bit laws $p,q$, the elementary bound $\ln z\le z-1$ gives
\[
 \begin{aligned}
 &\tfrac12D(p\Vert (p+q)/2)+\tfrac12D(q\Vert (p+q)/2)\\
 &\qquad\le\tfrac12\sum_c\frac{(p(c)-q(c))^2}{p(c)+q(c)}
 \le\sum_c(\sqrt{p(c)}-\sqrt{q(c)})^2 ,
 \end{aligned}
\]
omitting zero denominators. Thus $s\le4/(m-1)^2$ by the exact inner
product identity in \secref{sec:line}. Also $s>0$ since consecutive
bit laws differ.

For \emph{any} local preparation with a shared resource, the rejecting
projection annihilates the target on each edge. Therefore its
probability is at most the infidelity to the target. The line-game
one-copy gap forces
\[
 \E_{x,y}\!\left(1-\langle\psi_{xy}|\sigma_{xy}|\psi_{xy}\rangle\right)
 \ \ge\ \frac1{2m-1}\ \ge\ \frac16\sqrt{s}.
\]
The argument uses only nonsignaling of the final bit outputs. In
the commuting model one can use ordinary finite output registers and
an arbitrary commuting auxiliary resource.
\end{proof}
Since $s\to0$, even the loss probability cannot be bounded uniformly
by $O(s^\gamma)$ for $\gamma>1/2$. Together with the preparation
bound in \secref{sec:sampling}, this identifies the sharp power.

\paragraph{Realization by a two-copy test.}
The same charges occur in an actual conditioned strategy. Take two
copies and fix the first question pair to the first loop. The players
share a Bell pair with coherent bit $c$. On her second question $x$
Alice writes first answer zero
with amplitude $u_x(c)$ and one with amplitude
$\sqrt{1-u_x(c)^2}$, retaining $c$ as her second answer. Bob always
writes first answer zero and retains his bit as the second answer.
The first loop passes with probability $1/2$ and leaves exactly
$\psi_{xy}$ on the second pair. For the first-loop filter use
orthogonal row labels for Alice's pass and fail, and an identical
column pass label for Bob's zero. Bob's unused column can have a third
orthogonal label. The pass block of Alice's comparison is half the
target both before and after the question reference is discarded.
Both divergences are $\ln 2$, so $b_A=0$. Bob's comparison is the
uniform-bit comparison above. This realizes the charges for the
specified test questions, leaving open how much they can accumulate
over many coordinates.

\subsection{The cost of a uniform scalar filter}\label{sec:cost}

Sandhu \cite[Theorems~5.3 and~6.5]{budgets} gave obstructions for
positive factorizations, including an approximate filter obstruction
on a family with growing alphabets. Here we keep the answers binary
and allow signed real filters, with no symmetry or polynomial
assumption. We bound the cost of a \emph{uniform} Euclidean
factorization. Comparisons tailored to a particular distribution
or repeated strategy could cost less.

Take the binary acceptance matrix with the single forbidden pair
$(1,1)$. In $k$ positions let $F(a,b)$ be a filter, and suppose it
admits
\[
 F(a,b)=K\langle u_a,v_b\rangle,\qquad
 \|u_a\|,\|v_b\|\le1.
\]
The filter may be drawn independently from any fixed distribution of
filters with this common bound. Fix
$0<\alpha<1/16$ and $0<2\delta<\eta$. Consider the family of
one-position probability matrices
\[
 P_t=\begin{pmatrix}
 1/2+t&1/4-t\\
 1/4-t&t
 \end{pmatrix},\qquad 0\le t\le1/4 .
\]
Their two marginals are $\pi=(3/4,1/4)$, and $t$ is the probability
of failure. For $k$ independent draws define
$g(t)=\E_{P_t^{\otimes k},F}|F(a,b)|^2$.

\begin{proposition}[Uniform factorization cost]\label{prop:cost}
Suppose
\begin{equation}\label{eq:filterhyp}
 g(0)\ge\eta,\qquad
 g(t)\le\delta\quad(\alpha\le t\le1/16).
\end{equation}
Then
\begin{equation}\label{eq:filterlower}
 \ln(K^2/\eta)\ \ge\
 \frac{\ln2}{2\operatorname{artanh}(4\sqrt\alpha)}
       \ln\frac{\eta}{2\delta}
 -\ln\frac{\eta}{\delta}-\ln 2.
\end{equation}
\end{proposition}
For small $\alpha$ and $\eta/\delta\ge4$, \eqref{eq:filterlower} gives
$\ln(K^2/\eta)=\Omega(\ln(\eta/\delta)/\sqrt\alpha)$.
The left side includes the cost of normalization if perfect transcripts
are damped and $\eta=g(0)\le1$.

\begin{proof}
Let $D=\operatorname{diag}(\pi)$.
The matrix $D^{-1/2}P_zD^{-1/2}$ for complex $z$ is diagonal in a
fixed real orthonormal basis with eigenvalues $1$ and
$(16z-1)/3$. The first eigenvector is $\sqrt\pi$ and the other
eigenvalue follows from the trace. For $|z|\le1/8$ its norm is at most
one, also after taking the $k$th tensor power.

The polynomial $g(z)$, defined by expanding the expectation using
$P_z$ with the same real coefficients $|F(a,b)|^2$, has modulus at
most $K^2$ on that disk. Indeed $|F|^2$ has a factorization with
bound $K^2$ by tensoring each vector with its conjugate. Put the
vectors into direct sums weighted by $\sqrt{\pi^{\otimes k}}$. Both
direct-sum norms are at most one. The normalized tensor matrix above,
acting on the string index, gives the asserted bound by Cauchy--Schwarz.
Average over the filters if necessary.

For $d=\lceil\log_2(K^2/\delta)\rceil$, truncate the Taylor series
of $g$ at degree $d$. By Cauchy's coefficient bound the omitted
tail on $[0,1/16]$ is at most $K^2\sum_{j>d}2^{-j}\le\delta$.
The truncation $p$ satisfies $p(0)\ge\eta$ and
$\sup_{[\alpha,1/16]}|p|\le2\delta$.
The extremal property of Chebyshev polynomials gives
\[
 \eta\le 2\delta\,
 T_d\!\left(\frac{1+16\alpha}{1-16\alpha}\right)
 \le2\delta\exp(2d\operatorname{artanh}(4\sqrt\alpha)).
\]
For the first inequality map the interval linearly onto $[-1,1]$
with zero mapped to the displayed point outside it. If the normalized
polynomial exceeded $T_d$ there, scale it down to agree there.
Its difference from $T_d$ would have alternating signs at the $d+1$
extrema and an extra exterior zero, contradicting its degree.
Using $d\le\ln(K^2/\delta)/\ln 2+1$ and writing
$\ln(K^2/\delta)=\ln(K^2/\eta)+\ln(\eta/\delta)$ gives the claimed bound.
\end{proof}

\paragraph{Sharpness for a uniform loss test.}
Suppose $|F|\le1$ and $|F|^2\le e^{-R}$ whenever the empirical loss
is at least $\alpha/2$. This gives the upper bound in
\eqref{eq:filterhyp} with $\delta=e^{-R}+e^{-\alpha k/8}$.
Indeed, under $P_t^{\otimes k}$ the number $N$ of losses is binomial
with parameters $k,t$. For $t\ge\alpha$, Markov's inequality gives
\[
 \Pr\{N<\alpha k/2\}\le 2^{\alpha k/2}(1-t/2)^k
 \le \exp\bigl(-\tfrac12(1-\ln2)\alpha k\bigr)\le e^{-\alpha k/8}.
\]
Completeness is a separate hypothesis. To apply
Proposition~\ref{prop:cost} we also require $g(0)\ge\eta>2\delta$.
The zero filter satisfies both pointwise upper bounds and has $g(0)=0$.
If every perfect transcript passes with unit amplitude, we may take
$\eta=1$ whenever $2\delta<1$.

For this last case let $\alpha\downarrow0$ and $R\to\infty$ with
$R=o(\alpha k)$. Then $\delta\le2e^{-R}$ eventually, so
\eqref{eq:filterlower} forces $\ln K=\Omega(R/\sqrt\alpha)$.
For binary answers and $\alpha\le1/128$ the polynomial in
\eqref{eq:polynomial} attains this order. The cutoff $\alpha/2$ and
degree $d=\lceil(R+\ln 4)/(4\sqrt{\alpha/2})\rceil$ suffice by
\eqref{eq:decay} and \eqref{eq:factor}.

For a weak exponential test $F=\exp(-sN)$ the disk estimate alone gives
\[
 K^2\ge g(-1/8)=\left(1+\frac{1-e^{-2s}}8\right)^k.
\]
Thus a uniform bound $\ln K=O(ks^2)$ is impossible as $s\downarrow0$
even for one forbidden corner. This predicate always admits a
trivial winning answer. The obstruction concerns an inequality for
answer matrices and supplies no positive-gap game.

\paragraph{Auxiliary quantum registers.}

There is a related obstruction if the filter keeps the answer labels
and appends an auxiliary bipartite vector with coefficient matrix
$T_{ab}$, possibly unnormalized. The passing weight is
$w_{ab}=\|T_{ab}\|_2^2$. Here the subscript 2 denotes Hilbert--Schmidt
norm. The following assertion concerns a specific pair of uniform
dominations like \eqref{eq:domination}, before inserting a particular strategy.

Stack the $T_{ab}$ vertically over $a$ to form $C_b$ and horizontally
over $b$ to form $R_a$. Suppose there exist positive matrices $P,Q$
with
\[
 \begin{aligned}
 C_b C_b^*&\le P\quad\text{for every }b,&
 R_a^*R_a&\le Q\quad\text{for every }a,\\
 \Tr P_{aa}&\le K_A,&
 \Tr Q_{bb}&\le K_B .
 \end{aligned}
\]
The diagonal blocks refer to the answer labels. Then the scalar
\emph{weight} matrix $w$ has factorization bound $\sqrt{K_A K_B}$.
Indeed write $C_b=\sqrt P\,U_b$ and $R_a=V_a\sqrt Q$ for contractions,
by multiplying by inverse square roots on the supports. With $A_a$
the block row of $\sqrt P$ and $B_b$ the block column of $\sqrt Q$,
we have $T_{ab}=A_a U_b=V_a B_b$. Thus
\[
 w_{ab}=\Tr (B_b^* V_a^* A_a U_b)
       =\langle B_b U_b^*, V_a^* A_a\rangle_{\mathrm{HS}}.
\]
The two factors have norms at most $\sqrt{K_B}$ and $\sqrt{K_A}$.
Taking real parts gives a real factorization. Hence the disk argument
and \eqref{eq:filterlower} apply to $g(t)=\E w$ with $K^2$ replaced by
$\sqrt{K_A K_B}$. This extension does not cover comparisons chosen
only after the strategy is fixed, with bounds on the averaged
marginals alone.

\subsection{A sufficient condition for a quadratic rate}\label{sec:open}
The argument leading to \eqref{eq:allocation} discards two marginal
divergences. Could retaining them save the missing factor?
Fix a game with $\varepsilon>0$ and let $p$ denote the
probability of winning \emph{all} $n$ copies. Suppose that for every
strategy with $p>0$ we could construct $m\ge n/2$ views as in
\eqref{eq:target}--\eqref{eq:comparison}, with mean untested loss
at most $\varepsilon/16+o(1)$ and
\[
 \sum_i\bigl(b_{A,i}+b_{B,i}+D(q_i\Vert\mu)\bigr)
 \le C L^j \ln(1/p)+o(n)
\]
for absolute constants $C,j\ge0$. Here the limits are along independent
block powers of a strategy for the fixed game. Write $t$ for the left
side divided by $m$. If $\ln(1/p)/n\le c\varepsilon^2/L^j$, then
$t\le2Cc\varepsilon^2+o(1)$. Averaging the preparation errors and
the changes of question law as in \secref{sec:extraction} would give
\[
 \varepsilon\le3\varepsilon/16+6144\sqrt t+3t+o(1).
\]
Letting the number of blocks tend to infinity contradicts this
inequality for sufficiently small absolute $c>0$. For the exact
all-win test on half the coordinates, the loss condition already
follows from the sampling tail in \eqref{eq:rejection} since $Z\ge p$.
The open question is whether the displayed sum admits the proposed
bound for unrestricted predicates.

The normalization by a small success probability matters here.
Consider the binary family of \secref{sec:cost} with $\eta=1$ and
$\alpha\asymp\varepsilon$. To make the leakage negligible compared
with an exponentially small $p$, take, for example,
$R=2\ln(1/p)\to\infty$ with $R\le\alpha k/8$.
Then $\delta\le2e^{-R}=2p^2$ in the loss test above. For small gaps
\eqref{eq:filterlower} forces
$\ln K=\Omega(\ln(1/p)/\sqrt\varepsilon)$.
Thus charging the full uniform factorization cost in
\eqref{eq:budget} loses a factor of order $1/\sqrt\varepsilon$
even for binary answers. The actual entropy differences could be
smaller.

The forbidden corner has zero game gap and constrains the filter.
The line game has positive gap and constrains what one can prepare
from a single pair of entropy differences. Neither example settles
the proposed average bound or the optimal repetition exponent.

\section*{Scope of the numerical checks}
\addcontentsline{toc}{section}{Scope of the numerical checks}
The standard-library script \texttt{verify.py} checks the source
digests and runs finite examples. It enumerates deterministic line-game
strategies through six vertices, checks the first-hit bound for short
products and compares the exact Walsh sum with the CHSH value through
seven copies. Rational calculations also check a signed factorization
on 256 answer-string pairs, both matrix dominations, the polar splitting
in the resolvent proof and the auxiliary-register identity.

Floating-point comparisons include the exponential tails, square roots,
exterior polynomial growth and rate estimates. Other numerical examples
test noncommuting marginals, sampling in rotated eigenbases, modular
Fourier multipliers and the distinction between completeness and
suppression. These checks do not certify limits, identities for general
von Neumann algebras or inequalities quantified over all games.

\section*{Author contributions and AI disclosure}
\addcontentsline{toc}{section}{Author contributions and AI disclosure}
Peiwei Wu and Qian Peng conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}